\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,top=27mm,bottom=27mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{20,56,76}
\definecolor{accent}{RGB}{0,94,101}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=accent,urlcolor=accent,
 pdfauthor={Yu Masumoto},pdftitle={A finite-slope bound for the arithmetic Kakeya problem},
 pdfsubject={Sum-difference inequalities for finite real distributions}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal Q}
\newcommand{\LL}{\mathcal L}
\newcommand{\DD}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\al}{\alpha_{\mathrm{br}}}
\newcommand{\up}[1]{\lceil #1\rceil_{18}}
\newcommand{\dn}[1]{\lfloor #1\rfloor_{18}}
\newcommand{\whG}{\widehat\Gamma}
\newcommand{\row}[1]{\mathsf{#1}}
\newcommand{\key}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\bigfrac}{\frac{4233026954600901820674221172776313614189}
{2531459625303712535345341750856808961388}}
\DeclareMathOperator{\htq}{ht}
\DeclareMathOperator{\SD}{SD}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\huge\bfseries\color{ink} A finite-slope bound for the\\[3pt] arithmetic Kakeya problem\par}
\vspace{12pt}
{\large Yu Masumoto}\par
\smallskip
{\small\href{https://orcid.org/0009-0009-2981-0852}{ORCID 0009-0009-2981-0852}
\quad $\cdot$ \quad Revised 28 December 2026}
\end{center}
\begin{abstract}
We give an explicit finite set of rational slopes, excluding $-1$, for which the
sum--difference exponent at $-1$ is less than $1.672168464505154135$.
The bound holds for arbitrary joint laws of finitely valued real random
variables. We condition on projections of copies sharing one variable, and
apply a shorter sample inequality to the conditional distribution that remains.
A second choice in the proof is to retain two different inequalities for
the last projection estimate and for an intermediate change of the shared
projection. We give the recurrences and rounding rules for an exact rational
calculation. The number of directions is extremely large. The result
improves a previous finite-direction bound of the author and leaves open
the conjectured infimum of one.
\end{abstract}
\section{Statement and scope}\label{sec:intro}
For a finite set $R\subset\Q$ with $|R|\ge2$ let $\SD(R;-1)$ be the least constant in
\begin{equation}\label{eq:main}
 H(X_0-Y_0)\le \alpha\max_{r\in R}H(X_0+rY_0)
\end{equation}
for all jointly distributed, finitely valued real $X_0,Y_0$. We use
Shannon entropy. Define
\[
 \A(P)=2^{(100P)^{100}},\qquad M=\A^{\circ 10^{100000}}(2000),\quad
 \HH(H)=\{a/b:a,b\in\Z,\ |a|\le H,\ 1\le b\le H\}.
\]
The superscript with a circle denotes repeated composition.
\begin{theorem}\label{thm:main}
For the single set
\[
 R=\big\{(M+1+t)^{-1}-1:t\in\HH(M)\big\}
\]
we have $\SD(R;-1)\le\al$, where
\begin{equation}\label{eq:fraction}
 \al=\bigfrac<1.672168464505154135 .
\end{equation}
The set lies in $(-1,0]$ and is independent of the joint law.
\end{theorem}
\noindent Indeed $M+1+t\ge1$. The proof of the entropy bound occupies
the rest of the paper. There is no independence assumption on $X_0,Y_0$.

\begin{corollary}\label{cor:sets}
If $\varnothing\ne G\subset\R^2$ is finite and $\pi_r(x,y)=x+ry$, then
\[
 |\pi_{-1}G|\le\left(\max_{r\in R}|\pi_rG|\right)^{\al}.
\]
In particular this bounds $|G|$ if the differences on $G$ are distinct.
\end{corollary}
\begin{proof}
Choose one point of $G$ for each distinct difference. Give these representatives
equal mass. The left side of \eqref{eq:main} is $\log|\pi_{-1}G|$ and the
entropy of every input projection is at most the logarithm of its support
size, hence at most $\log|\pi_rG|$. Exponentiate. For a singleton difference
the argument also works, with left entropy zero.
\end{proof}

\subsection{Comparisons}
We use the entropy formulation of Green and Ruzsa \cite[Conjecture 2 and
Section 2]{GR} and the notation of Tao \cite[Section 1.1]{Tao}.
Tao defines the entropy exponent on rational-valued variables.
This gives the same exponent here. For any fixed finite list of
rational projections including the target, map the rational span of
the two finite real supports linearly over $\Q$ to $\Q$, avoiding
the finitely many kernels that would identify two distinct values in
any one projection. The construction in Lemma~\ref{lem:hash} below
gives such a map. Each projected law is preserved up to relabelling.
The arithmetic Kakeya problem asks whether the infimum over
permissible finite slope sets is one. We always choose the input
set before the joint law.

Katz and Tao \cite[Definition 3.1]{KT} use a cardinality
inequality for finite sets $G$ on which $\pi_{-1}$ is injective.
Their definition allows an implicit multiplicative constant.
The injectivity assumption is the one in the last assertion of
Corollary~\ref{cor:sets}. In this setting their Theorems 4.1--4.2
give the update
\[
 \beta\longmapsto\frac{3\beta^2+2\beta-2}{\beta^2+3\beta-2}
\]
and hence exponents approaching the largest real root
$\alpha_* = 1.6751308705\ldots$ of $x^3-4x+2=0$. The difference between the input and its image
has numerator $x^3-4x+2$, and the derivative has numerator
$7x^2-8x+2>0$ on $[\alpha_*,2]$. Starting at two the iterates
decrease to this root. The finite-set step in \cite[Theorem 4.2]{KT}
allows an extra positive loss which can be made arbitrarily small
at each of finitely many steps. The limiting comparison also allows
an arbitrarily small loss.

Davis \cite{Davis} reports the strict bound $\alpha_*-10^{-24000}$
for lines with rational coefficients and distinct slopes observed
at a fixed finite set of nonnegative integer times. For comparison, the argument below directly gives
a bound with exponent $\al$ for $|G|$ lines $a+td$ with distinct real $d$
at times in $\HH(M)$, by taking the uniform law on the lines. Clearing
the time denominators by a positive integer $L$ and translating
by an integer $q$ gives nonnegative integer times $Lt+q$, since
$a+td=(a-qd/L)+(Lt+q)d/L$. This coordinate change is invertible
on the family of lines and preserves distinct directions. A finite
configuration in a rational vector space can likewise be mapped to
one rational coordinate, preserving the distinct directions and the
equalities and inequalities of values at the finitely many times,
by the same kernel avoidance. This explains the numerical comparison
in the line model.
The earlier public revision \cite{Masumoto} gave
\[
 \frac{7614505328477690502278444259149}{4552926146260384056385613598509}
 <1.672442091935091373 .
\]
The earlier construction used $M=2^{10^{1700}}$ in the same
parametrization. Here we allow a much larger set. We compare the
coefficients for the problem with a choice of finite directions.
Our approach develops the corner method of Katz and Tao and the
use of conditional laws in Davis's argument. The reduction in
Lemma~\ref{lem:hash} is motivated by the homogenization result
of Pohoata and Zakharov \cite[Theorem 1]{PZ}. We prove the version
we need directly and do not assume any of these upper bounds.

The number of input directions matters. For the prescribed triple
$0,1,\infty$, with $\pi_\infty(x,y)=y$, Tomar \cite{Tomar} gives the
upper bound $1.8272963$ over the reals. For abelian groups without
$2$-torsion Farnamfar \cite{Farnamfar} gives
$\frac{209357544569848128}{114631769327023765}=1.826348\ldots$.
For arbitrary discrete abelian groups, Eriksson \cite{Eriksson}
and Dimweaker \cite{Dim} report the respective upper bounds
$1002539/550576$ and $5435582/2985125$. These estimates concern
the fixed triple. In the opposite direction Shin \cite{Shin} gives a lower bound
$\log 12/\log 4=1.79248\ldots$ already for integer-valued pairs.
In particular the coefficient in Theorem~\ref{thm:main} could not
hold for this triple. We make no priority claim.

\subsection{Structure of the proof}
A projection $P_t=A+tD$ with $A$ determined by $D$ will represent
a family of lines. We use an auxiliary graph to keep track of the
entropy lost under conditioning. An inequality valid for every such
pair of graphs will be called a \emph{row}. The main geometric step
(\secref{sec:corner}) takes two rows and produces an observation with
small mutual information. The sample argument
(\secref{sec:samples}) will force another observation to have large
mutual information. The two estimates apply to a common coupling.
Sections~\ref{sec:obs}--\ref{sec:exchange} give the resulting row
operations. The extra information available from two uses of the same
pair of samples matters in \secref{sec:exchange}.

There are two choices in the final calculation. First, after a sequence
of observations, one can apply a shorter version of the sample argument
to a new conditional law. Second, the coefficient used to charge a
change of shared projection disappears in the last step. We therefore
allow the row used in that last step to differ from the one feeding the
preceding estimates. The finite calculation is in
\secref{sec:certificate}. Section~\ref{sec:budget} supplies uniform
height bounds for all the constructions. In particular, the proof does
not take a limit over the input slope set.

\section{Entropy conventions and rows}\label{sec:rows}
All laws below have finite support. Use natural logarithms and omit
zero masses. Every assertion allows a further finite common condition
$C_*$, suppressed throughout. Thus $H(X)$ can stand for $H(X\mid C_*)$
and $I(X;Y\mid Z)$ for $I(X;Y\mid Z,C_*)$. All numerical extrema are
taken \emph{after} this averaging. We use the chain rule, nonnegativity
of conditional mutual information, subadditivity and invariance under
invertible recodings given the common condition. A conditional draw
uses fresh randomness and the stated kernel on each positive-mass
fibre. Off those fibres the choice of kernel is immaterial. Apart from
explicitly introduced auxiliary lotteries, positions are fixed
rationals independent of the value of $C_*$. Function and
independence assertions are also relative to $C_*$.

For clarity, $H(X)=-\sum_x p_x\log p_x$ on an unconditional law,
and conditional entropy is the mean of this expression over the
conditioning variable. Factoring a joint mass into marginal and
conditional masses gives $H(X,Y)=H(X)+H(Y\mid X)$.
The difference $I(X;Y)=H(X)-H(X\mid Y)$ is the mean of
$\log(p_{XY}/(p_Xp_Y))$ under the joint law, hence nonnegative
by $-\log t\ge1-t$. This argument applies on each conditional
fibre. It yields subadditivity and the upper bound by log support
size (compare to the uniform law). Telescoping gives
$I(X;Y,Z)=I(X;Y)+I(X;Z\mid Y)$. In particular a redraw $Z$ from
$Y$ alone satisfies $I(X;Z)\le I(X;Y)$, with equality if $Y$
is recoverable from $Z$. These facts also give entropy preservation
under invertible changes on the support.

\begin{lemma}[Graphs and weights]\label{lem:graphs}
For any nonempty finite input set $I$, it suffices to show
\begin{equation}\label{eq:output}
 pH(D)\le\max_{t\in I}H(A+tD)
\end{equation}
for graphs $A=A(D)$ under every common condition. In this case there
are weights $\pi_t\ge0$, $\sum\pi_t=1$, depending only on $I,p$, for
which the maximum can be replaced by the weighted average for all
pairs, also on every nonconstant affine image of $I$.
\end{lemma}
\begin{proof}
Conditional on $C_*$, draw a table of entries indexed by $d$, independent
of $D$, with each entry having the conditional law of $A$ given $D=d$.
Read the entry at $D$. The pair has the original law, conditioning on
the table preserves $H(D)$ and can only lower the averaged entropy of
each projection. The vectors $(H(A+tD)-pH(D))_{t\in I}$ form a convex
set, by mixing with a common condition. It misses the open negative
orthant. Here is the separation argument. Add the nonnegative orthant
and take the closure, obtaining a closed convex set $K$ still disjoint
from the open negative orthant. For $\delta>0$ take $z\in K$ nearest
to $v=-\delta{\bf1}$ (one can restrict to a closed ball).
Differentiating squared distance along segments gives
$(z-v)\cdot(x-z)\ge0$ for $x\in K$. Test $z$ plus each unit vector
to see that $z-v$ is nonnegative, and normalize this nonzero vector
to have sum one. Its scalar product with any $x\in K$ is at least
$-\delta$. A subsequential limit as $\delta\downarrow0$ in the
finite simplex works simultaneously for every $x$. Substitute
$(A+bD,dD)$ for $(A,D)$ with $d\ne0$ to transport these same weights.
\end{proof}

\key{The two graphs}
The inner graph is $A=A(D)$, $P_t=A+tD$, $u=H(D)$. The outer graph
is $X=X(Y)$, $B_s=X+sY$, $h=H(Y)$ and $H_0=h-m$. Write
$\mu,m$ for upper bounds on $H(P_t),H(B_s)$ at ordinary positions.
These are all rationals up to a specified height except for finitely
many excluded points. We may exclude zero. At distinct nonzero
inner positions $b,a$ and a nonzero outer position $s_*$ we may
instead specify
\begin{equation}\label{eq:slack}
 H(P_b)\le\mu-\Delta,\qquad H(P_a)\le\mu-\chi,\qquad
 H(B_{s_*})\le m-\Omega .
\end{equation}
The ordinary bounds need not hold at specified positions.

A readout of type 0 means that $X$ has the conditional law of $D$,
and type 1 that of $A$. In constructing an outer graph, identify $X$
with the required value and draw $Y$ from $X$ alone with its old
kernel. For extra data $J$ drawn on the inner side this gives
\begin{equation}\label{eq:loss}
 I(Y;J)=I(X;J)\le I(D;J),
\end{equation}
since $X$ is determined by $Y$. Conditioning on $J$ preserves the
old projection upper bounds in the averaged sense. We may translate
an intercept by a known quantity and multiply both outer variables
by the same known nonzero scalar to match a readout.

\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Row & Readout types & Upper bound for $H_0$\\
\midrule
$\row U$ & 0 & $B\mu-Cu+zm$\\
$\row V,\row C$ & each 0 and 1 & $B\mu-Cu+zm$\\
$\row T$ & 0 & $f\mu-gu-l\Delta-r\chi$\\
$\row W$ & 0 and 1 & $f\mu-gu-l\Delta-r\chi-o\Omega+\zeta m$\\
$\row E$ & 0 & $B\mu-Cu+zm-\mathcal K\Omega$\\
\bottomrule
\end{tabular}
\end{center}
Row names are sans serif. In particular $\row V$ is a row, while
$V$ in the corner calculation is a number. A specified row lists
its first inner margin at $b$ and its second at $a$. The two graphs
need only have the indicated marginal laws given each value of $C_*$.
We can always form a fresh coupling as in \eqref{eq:loss}.
Coefficient letters are local and all
stored entries are nonnegative. We require
$k=f-g-1>0$, $l,r,o,\zeta\ge0$, $l+r\le g+1$ and $l+o<f+1$
for the two inner specifications, taking absent coefficients as zero.
Ordinary rows have $B-C-1>0$. Initially the first five rows can
all be $4\mu-u$. Two ordinary inner positions recover $D$, so
$u\le2\mu$. One nonzero outer position together with $X$ recovers $Y$,
hence $H_0\le H(X)\le u$.

A row proved for nonnegative margins extends to signed ones. Exclude
each position with negative margin, specify an unused ordinary point
with margin zero, then relax the conclusion. This applies to a completed
row whose right side depends on positions only through the margins.
We will prove separately the signed case needed when the positions
also occur in a mutual information.

\section{The corner estimate}\label{sec:corner}
For three distinct positions $(a;c',b)$, take two independent samples
conditional on their common $P_a$. Define $e(a;c',b)$ to be the mutual
information between $P_{c'}$ on the first and $P_b$ on the second.
In particular $e(a;c',b)=e(a;b,c')$. Call the triple a parent, with
shared position $a$.

Now take samples 2 and 3 with the original marginals, sharing
$S=P_{b,2}=P_{b,3}$. Their joint law may carry data $F$.
Redraw 1 from $P_{a,2}$ alone, and 0 from $P_{c',1}$ alone.
Each redraw uses the original conditional kernel. Thus
\[
 \rho=e(a;c',b)=I(P_{c',1};S),\quad t_0=I(D_3;F),\quad
 d=I(D_2;F,D_3\mid S).
\]
Put $i'=I(D_0;F,D_3)=I(P_{c',1};F,D_3)\le\rho+d$.
The inequality follows by adjoining $S$ and using conditional data
processing. Take $\omega\ne0$, $s\ne0,-1$ and write
\begin{align*}
 L&=P_{c',1}+\omega D_3,& Z_s&=P_{a,2}+\lambda' D_3,&
 \lambda'&=\omega(1+1/s),\\
 y&=H(L\mid F)+t_0,& z_s&=H(Z_s\mid F)+t_0,&
 z_{\max}&=\max_s z_s .
\end{align*}
Then
\begin{equation}\label{eq:recover}
 (1+s)L=P_{c'+(c'-a)s,1}+sZ_s,\qquad
 I(D_0;F,L)=y+i'-u.
\end{equation}
For the latter identity use $P_{c',0}=P_{c',1}$, through which
0 was drawn, and the fact that given this value $L$ and $D_3$
determine each other.

\begin{lemma}[Corner]\label{lem:corner}
Use a type 0 row $(B,C,z_0,\mathcal K)$ on the $Z_s$ side and a
row $(f,g,z_1,l,o)$ on the $L$ side. Here $z_0,z_1$ multiply the
outer bound and $l,o$ are the first inner and the outer margin
coefficients. The second inner margin of the $L$ row is set to zero.
Choose $\nu=0$ to use type 1 on the $L$ side, or $\nu=1$ to use
type 0 there and the original type 0 outer graph, with $o=0$.
Let $k_B=B-C-1$, $k=f-g-1$ and define
\begin{equation}\label{eq:cornercoeff}
\begin{aligned}
 Z_1&=(3+2B+C+z_0)/k_B,& Z_2&=(3+2C)/k_B,\\
 J&=Bf/(k_B k),& V&=1+(1-\nu)/k,\\
 a_0&=\big[f(1+Z_1)+2g+1+\nu+(1-\nu)z_1\big]/k,
 &d_0&=1+(fZ_2+3g+2)/k,\\
 J_b&=\big[f(C+1+\mathcal K)/k_B+g+\nu+l+o\big]/k,
 &J_a&=(f/k_B+g+\nu)/k .
\end{aligned}
\end{equation}
Write $G=a_0\mu-d_0u+\nu(z_1m-H_0)/k-J_b\Delta-J_a\chi$.
For each required $s$, suppose that conditional on $(F,Z_s)$
there is an inner graph on sample 3 with difference a known
nonzero multiple of $D_3$ and ordinary projection bound
$2\mu-z_s-\DD$. Its intercept may be any function of that
difference given the condition. An extra independent index in
this call alone is allowed, with the ordinary bound averaged
over that index. Then
\begin{equation}\label{eq:corner}
 y+i'-u\le G-J\DD+(J-V)d+Vi'.
\end{equation}
One may use the same bound for the maximum $\Gamma'$ of the left
side over a finite set of $\omega$ if the hypotheses hold throughout.
\end{lemma}
\begin{proof}
Given $D_3,Z_s$ we recover sample 2 from $P_{a,2},S$.
Given $D_1,L$ we recover 3 and then 2. Since
$H(D_2\mid F,D_3)=u-H(S)-d$ and the redraw of 1 costs $u-H(P_a)$,
\begin{align*}
 u_z&=H(D_3\mid F,Z_s)=2u-H(S)-z_s-d
      \ge 2u-\mu+\Delta-z_s-d,\\
 u_y&=H(D_1\mid F,L)=3u-H(S)-H(P_a)-y-d
      \ge 3u-2\mu+\Delta+\chi-y-d.
\end{align*}
For the first row use $P_{a,2}=Z_s-\lambda'D_3$ as the new outer
intercept and redraw the difference from it. The original graph
$(P_a,D)$ gives the outer law. Conditional on $(F,Z_s)$, the
intercept has entropy $u_z$, so the difference loses $H(P_a)-u_z$.
The ordinary outer bound is $\mu$, with margin $\Delta$ at $b-a$.
A known translation and a simultaneous scaling on the outside give
the type 0 identification, also if the inner difference is a known
nonzero multiple of $D_3$. Thus
\[
 u-2\mu+\chi+u_z\le B(2\mu-z_s-\DD)-Cu_z+z_0\mu-\mathcal K\Delta.
\]
Consequently
\begin{equation}\label{eq:z}
 z_s\le Z_1\mu-Z_2u-\frac{B\DD+(C+1+\mathcal K)\Delta+
                  \chi-(C+1)d}{k_B}.
\end{equation}

For the second row use the inner graph
$(P_{c',1},(c'-a)D_1)$ conditional on $(F,L)$. By
\eqref{eq:recover}, its ordinary bound is $\mu+z_{\max}-y$.
Indeed the pair consisting of $L$ and the indicated projection is
determined by that projection and $Z_s$. Include
$s_b=(b-c')/(c'-a)$ in the maximum when a margin is needed, giving
the further saving $\Delta$ there.
For $\nu=0$ redraw from $P_{c',1}$ with the original law of
$(P_{c'},(c'-a)D)$. The loss is $y+i'-u$, and dropping the
condition on the outer projection at $s_b$ gives the same margin
$\Delta$. For $\nu=1$ redraw from $D_1$ using the given outer
graph, with matching scaling. The loss is $u-u_y$. We get, respectively,
\begin{align*}
 2u-\mu-y-i' &\le f(\mu+z_{\max}-y)-gu_y+z_1\mu-(l+o)\Delta,\\
 H_0-u+u_y &\le f(\mu+z_{\max}-y)-gu_y+z_1m-l\Delta .
\end{align*}
Insert the lower bound for $u_y$ and \eqref{eq:z} and divide
by $k$. The coefficient of $d$ in $y+i'-u$ is
$[f(C+1)/k_B+g+\nu]/k=J-V$, giving \eqref{eq:corner}.
\end{proof}

\key{Ordinary use and output}
Take $F$ empty and draw 2 and 3 independently given $S$.
Then $d=0$ and $i'=\rho$. For an ordinary $g'$ choose
\begin{equation}\label{eq:child}
 v=\frac{a(g'-b)-\lambda'b}{g'-b-\lambda'},\qquad
 Z_s=\frac{a-b}{v-b}P_{v,2}+\frac{\lambda'}{g'-b}P_{g',3}.
\end{equation}
Exclude $g'=b,b+\lambda'$ and collisions of the positions.
The identity uses $P_{b,2}=P_{b,3}$. Bounding the joint entropy of
the two projections by $2\mu-e(b;v,g')$ proves the hypothesis with
$\DD=0$ and, more generally, with any common lower bound on these
child costs. For an ordinary parent with no specifications choose
$\rho$ minimal over a set containing all its children, as justified
in \secref{sec:budget}. Then $\DD=\rho$, whence, for $J>V+1$,
\begin{equation}\label{eq:ordinary}
 \Gamma'\le G-(J-V)\rho,\qquad \Gamma'+i'\le G .
\end{equation}
In particular $G\ge0$. Using $\nu=0$ on two ordinary rows gives
\eqref{eq:output} with $p=d_0/a_0$. A fixed parent, possibly
specified, only needs $\Gamma'\le G+V\rho$ and does not require
minimization.

\section{Sample inequalities}\label{sec:samples}
Here $X,Y$ are any two finite real variables. A pair $(K,L)$ stands
for an inequality
\begin{equation}\label{eq:sample}
 K I(X;Y)\le H(Y)-H(X)+Le,\qquad
 e=\max_{\lambda\in\LL} I(X;Y+\lambda X)
\end{equation}
on a fixed finite $\LL\subset\Q\setminus\{0\}$. We always include
$1,2$ and may enlarge the set.

\begin{lemma}[Removing the graph hypothesis]\label{lem:hash}
If \eqref{eq:sample} holds for $X=X(Y)$ under every common
condition, $K\ge1$ and $L\ge2K$, it holds for arbitrary pairs
on the same multiplier set.
\end{lemma}
\begin{proof}
Two distinct projections recover the pair. Each has entropy
at most $H(Y\mid X)+e$, since conditional on $X$ it is a translate
of $Y$. Thus
\[
 I(X;Y)+H(X)-H(Y)=H(X)-H(Y\mid X)
 =H(X,Y)-2H(Y\mid X)\le2e.
\]
When $H(X)>H(Y)$, use $K(H(Y)-H(X))\le H(Y)-H(X)$ and $2K\le L$. Write $r=H(X\mid Y)\le H(Y\mid X)$ in the remaining case.
If $r=0$ we are done.

Fix $0<2\delta<r$. On the rational span of both supports choose a
rational-linear map to $\Q$ injective on each support and each
required projection support. This avoids finitely many proper
hyperplanes in the dual space. For instance in a basis, evaluating
against $(1,t,\ldots,t^{d-1})$ for an integer $t$ outside finitely
many polynomial root sets works in dimension $d>0$. Take the union
of the supports over the conditioning values. Reduce the images
modulo a fixed prime $\mathfrak p$ large enough to preserve all these distinctions, denominators and
the required nonzero multipliers. The prime depends on the original
law and $\LL$ and is used solely to construct a condition.
Take $N$ independent copies of the full triple including $C_*$.
Write $j=\lfloor N(r-2\delta)/\log\mathfrak p\rfloor$,
$\ell=j\log\mathfrak p$. For a single $j\times N$ matrix $\phi$
over $\mathbb F_{\mathfrak p}$ put
$J_X=\phi X^N$, $J_Y=\phi Y^N$, using the reduced coordinates.
We can arrange simultaneously that
\[
 H(J_X\mid Y^N,C_*^N),\ H(J_Y\mid X^N,C_*^N)\ \ge\ell-o(N).
\]
To see this, let $(Z,V)$ be $(X,(Y,C_*))$ or $(Y,(X,C_*))$.
For the realized values the variables
$-\log\Pr(Z_i\mid V_i)$ are bounded, independent, and have mean
at least $r$. The event $\mathcal G$ that their sum is at least
$N(r-\delta)$ has complement of probability $\xi_N=O_\delta(1/N)$,
by the variance bound for a sum of independent variables. On fibres
$V^N=v$ with $q_v=\Pr(\mathcal G\mid v)\ge1/2$, condition also on
$\mathcal G$. Every mass $p_z$ of the resulting string law is at
most $2\exp[-N(r-\delta)]$. The total probability of the other
fibres is at most $2\xi_N$.

Choose the entries of $\phi$ independently and uniformly. For two
distinct strings their reduced difference has a nonzero coordinate.
In each row the entry in that column has a unique value making the
dot product zero once all other entries are fixed. Thus, if $p^\phi$
is the image law on a retained fibre,
\[
 \E_\phi\sum_w (p_w^\phi)^2
 =\sum_z p_z^2+\mathfrak p^{-j}\sum_{z\ne z'}p_zp_{z'}
 \le e^{-\ell}(1+2e^{-N\delta}).
\]
Convexity of $-\log$ applied first with weights $p_w^\phi$ and then
over the matrices gives $\E_\phi H(p^\phi)\ge
\ell-\log(1+2e^{-N\delta})$. Unconditioning the event can only
increase the mean entropy. Weighting the retained terms by
$\Pr(v)q_v$ gives
\[
 \E_\phi H(\phi Z^N\mid V^N)
 \ge (1-3\xi_N)\big[\ell-\log(1+2e^{-N\delta})\big]
\]
for all large $N$. Here the entropy for each matrix is evaluated
with that matrix fixed. Both deficits from $\ell$ are nonnegative
and their expected sum is $o(N)$, so one deterministic matrix works
for both. No matrix is chosen separately on a fibre.

Suppress $C_*^N$ again. Under $J=(J_X,J_Y)$, joint entropy drops by
$H(J)=2\ell-o(N)$, since $H(J_Y\mid J_X)\ge H(J_Y\mid X^N)$.
The two individual drops are $\ell+o(N)$, by subtracting the opposite
conditional hash entropy. Thus mutual information and the difference
of the two entropies change by $o(N)$. For $W=Y^N+\lambda X^N$ the value
$J_Y+\bar\lambda J_X$ is both a function of $W$ and a function
of $J$, where $\bar\lambda$ denotes the reduction of $\lambda$.
Its entropy given $X^N$ equals $H(J_Y\mid X^N)\ge\ell-o(N)$. So the projection entropy drops by at least
$\ell-o(N)$, whereas $H(Y^N\mid X^N)$ drops by at most $\ell$.
The maximum in \eqref{eq:sample} increases by at most $o(N)$ relative
to $Ne$. Moreover
\[
 H(X^N\mid Y^N,J)=Nr-H(J_X\mid Y^N)
 \le 2\delta N+\log\mathfrak p+o(N).
\]
The strings themselves still have real entries. Apply one real
linear form injective on all the finite supports in question,
including those of their projections. This preserves the entropies
and the projection identities. Now condition on a table generating
the first coordinate from the second, as in Lemma~\ref{lem:graphs}.
The table is independent of the second coordinate given the current
condition. Its information about the pair is exactly the remaining
conditional entropy of the first. Every individual entropy drop is
bounded by this quantity, and every mutual information change between
functions of the pair is bounded by it. Indeed, if the table is $T$
and the two functions are $B,C$, the change is
$I(B;T\mid C)-I(B;T)$, a difference of two numbers between zero
and the table information. With $b_N=2\delta N+\log\mathfrak p+o(N)$,
the graph inequality therefore implies
\[
 K N I(X;Y)\le N[H(Y)-H(X)+Le]+(K+1+L)b_N+o(N).
\]
Here the bounds on the projection errors hold simultaneously because
$\LL$ is fixed and finite. Divide by $N$, let $N$ tend to infinity
for fixed $\delta$, then let $\delta$ decrease to zero. The field
was used only to define a condition on real variables.
\end{proof}

\begin{lemma}[Ordinary sample sequence]\label{lem:ordinarysample}
Given an output $0<p<1$ in \eqref{eq:output}, for $n\ge2$ one can use
\begin{equation}\label{eq:basic}
 K^0_n=n-2+1/q,\qquad L^0_n=\binom n2+n/q,\qquad q=1-p.
\end{equation}
\end{lemma}
\begin{proof}
On a graph $X=X(Y)$ put $x=H(X)$, $u_*=H(Y\mid X)$ and draw
$Y_1,\ldots,Y_n$ independently given $X$. Set $a_j=j-1$.
For later use allow fixed nonzero rational $\beta_j$, with $\beta_1=1$.
Let
\[
 F_k=(\beta_jY_j+a_jX-Y_1)_{2\le j\le k},\quad
 h_k=H(Y_1\mid F_k),\quad R_k=x-ke .
\]
Whenever $(a_j+t)/\beta_j\in\LL$ for every $j\le k$,
\begin{equation}\label{eq:hk}
 H(Y_1+tX\mid F_k)\le h_k-R_k .
\end{equation}
Indeed, $(Y_1+tX,F_k)$ is equivalent to the tuple of
$\beta_jY_j+(a_j+t)X$ for $j\le k$, each of entropy at most $u_*+e$.
Also $H(F_k)=x+ku_*-h_k$ by recovery from $Y_1,F_k$.

Take $\beta_j=1$ here. Include the multipliers $a_j-a_i$ for $j<i$.
Given $F_{k+1}$ and $Y_1-a_{k+1}X$ we recover $Y_{k+1}$, hence $X,Y_1$.
Thus $h_{k+1}\le h_k-R_k$. Translate the output positions to a positive
set $I$ by Lemma~\ref{lem:graphs}. Include $a_j+1/b$ for $b\in I$,
since $X+bY_1=b(Y_1+X/b)$. Apply \eqref{eq:output} under $F_n$
to obtain $p h_n\le h_n-R_n$. Combining with $h_1=x+u_*$ gives
\[
 x-ne\le q\big(u_*-(n-2)x+\tbinom n2 e\big).
\]
This proves the graph case. The coefficients satisfy $K^0_n\ge1$,
$L^0_n-2K^0_n=\binom n2-2n+4+(n-2)/q>0$.
Lemma~\ref{lem:hash} finishes the proof.
\end{proof}

\subsection{Reusing a shorter conditional inequality}\label{sec:nested}
We describe a second construction of \eqref{eq:sample}. Its inputs
are a lower output $p_0\le p$, an already proved row $\row E=(f,g,z,w)$,
and certain shorter sample inequalities. For each $1\le k<n$ take
$(K,L)$ from \eqref{eq:basic} with $p_0$ and length $k(2n+1-k)+2$.
At $k>1$ take $(P,Q)$ at length $n+1-k$ either from \eqref{eq:basic}
with $p_0$, or from the present construction at that shorter length.
We specify which choice is made in \secref{sec:certificate}.

Keep the graph notation in Lemma~\ref{lem:ordinarysample}. In this
subsection set
\[
 s_k=H(X\mid F_k),\quad B_k=s_k-R_k,\quad V_k=Y_1-a_{k+1}X,\quad
 r_k=H(X\mid F_k,V_k)=R_k+\rho_k .
\]
Take $Z=\beta_{k+1}Y_{k+1}-V_k$ and $J_k=I(V_k;Z\mid F_k)$.
The next multiplier will be selected before adjoining $Z$ to $F_k$.

\begin{lemma}\label{lem:nested}
With a fixed finite enlargement of $\LL$ one can arrange
\begin{equation}\label{eq:nest}
\begin{aligned}
 h_{k+1}&=h_k-R_k-\rho_k-J_k,\qquad \rho_k\ge0,\\
 (Q-P-1)B_k&\ge(P+1)R_k-h_k\quad(k>1),\qquad B_1=e,\\
 LJ_k&\ge(K-1)B_k+h_k-u_*-2R_k-(K+1)\rho_k .
\end{aligned}
\end{equation}
At $k=n-1$, with $w'=\min\{w,(f-g-1)(K-1)/L\}$, we also have
\begin{equation}\label{eq:last}
 0\le(f-g)h_n-fR_n+z(h_k-R_k)-w'(h_k-2R_k-B_k)-R_k+J_k .
\end{equation}
\end{lemma}
\begin{proof}
Since $X$ is a function of $Y_1$, $H(V_k\mid F_k)=h_k-r_k$.
Use \eqref{eq:hk} at $t=-a_{k+1}$ to get $\rho_k\ge0$.
The pair $(V_k,Z)$ determines $Y_{k+1}$, hence $X,Y_1$, and
$F_{k+1}=(F_k,Z)$. This proves the first line.

The second line is where the recursion enters. Under $F_k$ the pair
$(\lambda X,Y_1)$ is still a graph. For each multiplier $b$ of its
shorter inequality prepare $t=\lambda b$ in \eqref{eq:hk}. A positive
integer $\lambda$ avoiding the zeros $a_j+\lambda b=0$ exists among
$1,\ldots,1+k|\LL_{\rm short}|$. Then
\[
 I(\lambda X;Y_1+\lambda bX\mid F_k)
 \le h_k-R_k-H(Y_1\mid X,F_k)=B_k .
\]
Apply the shorter inequality to get $Ps_k\le h_k-s_k+QB_k$.
Copies used by this application are drawn afresh from the conditional
law given $(X,F_k)$. The original samples need not remain independent
given these observations. The empty condition at $k=1$ gives $B_1=e$.
Thus only strictly shorter graph inequalities are called, and the
recursion starts at $n=2$.

For the last line apply the ordinary general-pair inequality to
$(V_k,Y_{k+1})$ under $F_k$. Since the fresh sample determines $X$
and is independent of the past given $X$,
\[
 H(Y_{k+1}\mid F_k)=s_k+u_*,\qquad I(V_k;Y_{k+1}\mid F_k)=s_k-r_k.
\]
Taking $\beta_{k+1}=-1/t$ for a maximizing multiplier $t$ makes the
maximum equal to $J_k$. Substitution gives the claimed bound. All
possible values of every $\beta_j$ come from the displayed ordinary
lengths. Prepare \eqref{eq:hk} for their union, including the final
positions below. None of these choices changes an earlier $F_k$.

For \eqref{eq:last} use the graph $(V_k,Y_1)$ under $F_k$ as outer
graph and $(X,V_k)$ under $F_n$ as inner graph. Given $Z$, $V_k$
determines $X$. Redraw the outer difference from $V_k$ using its law
under $F_k$. The loss is $J_k$. The inner entropy of the difference
is $h_n$. The ordinary outer and inner bounds are $h_k-R_k$ and
$h_n-R_n$, since
\[
 V_k+sY_1=(1+s)(Y_1-a_n X/(1+s)),\qquad
 X+tV_k=t(Y_1+(1/t-a_n)X).
\]
Omit poles and the positions giving a zero multiplier. At the
specified outer point $s=-1$ the value is $-a_nX$, of entropy at
most $s_k$. This uses no hypothesis about the target projection.
The outer margin is $h_k-R_k-s_k$. We may weaken $w$ to $w'$ first
for a nonnegative margin, then extend the completed row to signed
margins. Applying it with $H_0=R_k-J_k$ gives \eqref{eq:last}.
\end{proof}

\key{Extraction rule}
Work back from \eqref{eq:last}. Replace $h_{k+1}$ by the first
line of \eqref{eq:nest}. If the current coefficients of
$J_k,\rho_k,B_k$ are $-c,-d,v$, require $c\ge0$ and
\[
 -d+c(K+1)/L\le0,\qquad v-c(K-1)/L\le0 .
\]
Insert the lower bound on $J_k$, set $\rho_k$ to zero, then use the
lower bound on $B_k$ with $Q>P+1$ or $B_1=e$. Each substitution
increases the right side. In the last step $c=f-g-1$, $d=f-g$,
$v=w'$. Earlier $c=d$ and $v=0$. End with $h_1=x+u_*$, obtaining
$0\le a u_*-b x+c'e$. Check $a>0$, $b\ge a$, $c'\ge 2b$.
Round $b/a$ down and $c'/a$ up as in \secref{sec:certificate}.
This gives \eqref{eq:sample} by Lemma~\ref{lem:hash}. Only the graph
case is needed inside the shorter recursive calls. There is no
accumulation of limiting errors in those calls.

\section{Observations and weighted output}\label{sec:obs}
Return to the two graphs. Couple $D$ with a finite tag $U$ and
a real noise variable $N$. For an observation centre $c$ put
\[
 t_0=u-H(N\mid U),\quad i=I(D;U,N),\quad
 \Gamma=\max_{\alpha\ne0}I(D;U,N+\alpha P_c).
\]
A maximum without an explicit range uses a prepared finite range,
as in \secref{sec:budget}. We may equally use the reciprocal form
$P_c+\omega N$. Require $c\ne0$ for type 1. Put
$W'=(U,N+\gamma P_b)$, $T=I(D;W')$ for $b\ne c$, $\gamma\ne0$.
Then
\begin{equation}\label{eq:shift}
 H(P_j\mid W')\le H(P_j)+\Gamma-T\quad(j\ne c,b),\qquad
 I(D;W'\mid P_b)\le i .
\end{equation}
Indeed, for $\alpha=\gamma(j-b)/(j-c)$ the two untagged observations
differ by a multiple of $P_j$. Given $U,P_j$ their entropies agree.
Their entropies given $U$ differ by $T-I(D;U,N+\alpha P_c)$, so
$I(P_j;W')\ge T-\Gamma$. Given $P_b$, the data $W'$ are equivalent
to $U,N$, and $P_b$ is determined by $D$.

We will also use an output with one specification. Apply $\row W$
to identical inner and outer graphs $(A,D)$ with $m=\mu$,
$s_*=b$, $\Omega=\Delta$, and the second margin zero. Then
\begin{equation}\label{eq:tilt}
 p_\circ H(D)\le\mu-w_\circ\Delta,\qquad
 p_\circ=\frac{g+1}{1+f+\zeta},\qquad
 w_\circ=\frac{l+o}{1+f+\zeta}<1 .
\end{equation}

\begin{lemma}[Observation bound]\label{lem:observation}
Take either ordinary output $p$ with $q=1-p$ or specified output
\eqref{eq:tilt} with $q=1-p_\circ$. Choose a sample pair $(K,L)$ and set
\[
 \sigma=1/L,\quad\tau=K/L,\qquad
 x=q(1-\sigma-\tau),\quad y=q(1-\sigma),\quad z=q\sigma .
\]
For an observation without a sample pair use $\sigma=\tau=0$.
For fixed $\alpha\ne0$ put $L'=N+\alpha P_c$,
$\theta=I(D;U,L')$, $j_Y=I(Y;U)$. There is a prepared $\lambda\ne0$
such that, with $W_s=(U,L'-X/(\lambda s))$ and $T_s=I(D;W_s)$,
\begin{equation}\label{eq:observation}
 \overline T\ge(1-z)H_0-yu-zm-x\theta+y(t_0+i)-(y-x-z)j_Y.
\end{equation}
For ordinary output $\overline T$ is the weighted mean of $T_s$
with the output weights on any admissible affine image avoiding
zero. One may use its maximum instead. For specified output take
the maximum over the ordinary points together with $s_*$ and add
$w_\circ\Omega$ on the right.
\end{lemma}
\begin{proof}
Draw $Y$ as in \eqref{eq:loss}. Let $a_Y=I(Y;U,L')\le\theta$.
Apply \eqref{eq:sample} under $U$ to $(L',Y)$, choosing a maximizing
$\lambda$. Set $R'=Y+\lambda L'$,
$v=H(Y\mid U,R')=H(L'\mid U,R')$. Since
$H(L'\mid U,D)=H(N\mid U,D)=u-t_0-i+I(D;U)$,
we have $h_L:=H(L'\mid U)=u-t_0-i+\theta$. Moreover
$I(L';Y\mid U)=a_Y-j_Y$. For each multiplier the information
$I(L';R'\mid U)$ is $h_L-v$. At its maximum the sample inequality
becomes
\[
 K(a_Y-j_Y)\le h-j_Y-h_L+L(h_L-v).
\]
Here $K,L$ are numbers and $L'$ is the observed random variable.
Dividing by $L$ gives
\[
 v\le(1-\sigma)(u-t_0-i+\theta)+\sigma h-\tau a_Y+(\tau-\sigma)j_Y .
\]
Without a sample take $\lambda=1$ and use $v\le H(L'\mid U)$.
Now $R'-B_s/s=\lambda L'-X/s$ and
$H(R'\mid U)=h-a_Y+h_L-v$, by computing
$H(Y,L'\mid U)$ in the coordinates $(R',L')$.
Put $\Omega_s=\Omega$ at $s_*$ in the specified case and zero
elsewhere. The second component of $W_s$ has entropy
$u-t_0-i+T_s$ given $U$, by the same calculation as for $L'$.
Consequently
\begin{align*}
 H(B_s\mid U,R')
 &=H(B_s\mid U)+H(R'\mid B_s,U)-H(R'\mid U)\\
 &\le m-\Omega_s+u-t_0-i+T_s-(h-a_Y+h_L-v)\\
 &=v-H_0+T_s-\theta+a_Y-\Omega_s .
\end{align*}
For the ordinary output apply Lemma~\ref{lem:graphs} with common
condition $(U,R')$, so the left side after weighting is at least
$p v$. For the specified output take $\overline T=\max_s T_s$
including $s_*$ and use the last line with $T_s$ replaced by
$\overline T$ as a common bound, retaining the saving at $s_*$.
Apply \eqref{eq:tilt} to the conditional graph $(X,Y)$.
In both cases, with $w_\circ=0$ in the ordinary case,
\begin{align*}
 \overline T-w_\circ\Omega
 &\ge H_0-qv+\theta-a_Y\\
 &\ge H_0-y(u-t_0-i+\theta)-zh
       +\theta-(1-q\tau)a_Y-q(\tau-\sigma)j_Y .
\end{align*}
Use $a_Y\le\theta$ from the redraw, $1-q\tau\ge0$,
$h=H_0+m$, $x=y-q\tau\ge0$ and $q(\tau-\sigma)=y-x-z$.
This proves \eqref{eq:observation}, including the no-sample case.
The choice of $\lambda$ maximizes a single averaged information
under the common condition. For ordinary output this choice precedes
the choice of affine image, so it applies to all its positions at once.
\end{proof}

Each $W_s$ is a shifted observation in \eqref{eq:shift}. Its centre is
$c-1/(\lambda\alpha s)$ in type 0, and
$c/(1-1/(\lambda\alpha s))$ in type 1. We avoid zeros, poles and
specified inner points. For a specified outer position we choose
$\alpha$ avoiding these exceptions for all candidate $\lambda$.

\key{Making the row $\row E$}
Use the ordinary corner \eqref{eq:ordinary} with $\row U,\row V$ and
$\nu=0$. Take $D=D_0$, $N=D_3$, $c=c'$ with no tag.
Then $\Gamma+i\le a_0\mu-d_0u$ and $t_0=0$. Apply
Lemma~\ref{lem:observation} with \eqref{eq:tilt} from $\row W$.
At a maximizing $s$ take the centre $b$ ordinary. By \eqref{eq:shift}
the new inner bound given $W_s$ is $\mu+\Gamma-T_s$, and $b$
saves at least $\Gamma-i$ relative to it. Applying $\row T$
with this specification and \eqref{eq:loss} gives
\[
 kT_s\le f\mu-gu-H_0+(f-l)\Gamma+li .
\]
Here and in this paragraph $f,g,l,k$ are from $\row T$.
Combining the two bounds for this same $T_s$ gives coefficients
$R_*=f-l+kx$ and $l-ky$ on $\Gamma,i$ respectively.
If $R_*\ge\max(0,l-ky)$ we obtain the row
\begin{equation}\label{eq:E}
 [1+k(1-z)]H_0\le(f+R_*a_0)\mu-(g-ky+R_*d_0)u+kzm-kw_\circ\Omega .
\end{equation}
Normalize by the positive left coefficient. This is type 0.

\section{Updating the specified rows}\label{sec:specified}
The update of $\row W$ uses two conditional copies and the update
of $\row T$ uses four. We give both eliminations so that the calculation
below can start at $4\mu-u$.

\subsection{A preliminary inequality with a parent cost}
Take $b,a$ as in \eqref{eq:slack}, choose $v$ ordinary and distinct
from them, and put $e=e(a;v,b)$. Use the corner with $\row E$ on
the first side and the row being updated on the second, with
$z_1=\zeta$. For $\row W$ take $\nu=0$ and for $\row T$ take
$\nu=1$, $o=\zeta=0$. Use $\DD=0,F$ empty and the fixed-parent
construction. We have $\Gamma\le G+Ve$, $i=e$ for the untagged
observation at $v$. For $\row W$ use \eqref{eq:tilt} and the
specified maximum in Lemma~\ref{lem:observation}. For $\row T$ use
ordinary output without a sample. Write $w_\circ=0$ for this latter
choice. At the same maximizing position $s$, whose observation
centre avoids both specifications, \eqref{eq:shift} preserves both
margins relative to the conditional inner bound. The old outer
bounds also persist by redrawing. Thus
\begin{align*}
 T_s&\ge(1-z)H_0-yu-zm-x\Gamma+ye+w_\circ\Omega,\\
 kT_s&\le f\mu-gu-H_0+\zeta m+f\Gamma-l\Delta-r\chi-o\Omega .
\end{align*}
With $F_*=f+kx$, this gives
\begin{equation}\label{eq:pre}
\begin{split}
 [1+k(1-z)]H_0\le{}& f\mu-(g-ky)u+(\zeta+kz)m-l\Delta-r\chi\\
 &-(o+kw_\circ)\Omega+F_*G+(F_*V-ky)e .
\end{split}
\end{equation}
Move the $H_0$ term in $F_*G$ to the left, divide and denote
the result by
\begin{equation}\label{eq:preform}
 H_0\le a_1\mu-d_1u+z_s m-L_1\Delta-N_1\chi-O_1\Omega+t e .
\end{equation}
Here $z_s$ is just a coefficient, and $t>0$. This derivation allows
either sign of $\Delta$. In particular we used the actual $b$ in
the parent throughout. It is the already completed rows inside the
corner and after conditioning that allow signed margins.

\subsection{The copy inequalities}
For the following updates we may assume the input margins nonnegative.
Given $P_a$, draw $S_1,\ldots,S_j$ independently with the law of $P_b$
given $P_a$, independently of the original sample. Use $S^j$ for
the tuple. Put
\[
 \epsilon=I(P_a;P_b),\quad E_j=I(P_a;S^j)=I(D;S^j),\quad
 e_j=\min_{v\in I_j} I(P_v;S^j),\quad d_j=E_j-e_j,\quad e=e_1 .
\]
Take ordinary lists $I_4=I_3=I_2\subseteq I_1$ of admissible $v$.
Use $I_2$ for the old rows and allow $I_1$ to cover the conditional
use of \eqref{eq:preform} at every $v\in I_2$. We have
\begin{equation}\label{eq:copies}
 \epsilon\le2\mu-u-\Delta-\chi,\quad
 d_j\le j(\epsilon-e),\quad
 I(P_b;S^j)=\epsilon+E_j-E_{j+1}.
\end{equation}
The first inequality uses recovery of $D$.
For $v\in I_j\subseteq I_1$,
$H(S^j\mid P_v)\le j[H(S_1)-e]$ and
$H(S^j\mid D)=jH(S_1\mid P_a)$, giving the second.
For the third, adjoin $P_b$ as an exchangeable next copy and
expand $I(P_a;S^j,P_b)$ in both orders.

Set $R_0=f\mu-gu-H_0-o\Omega+\zeta m$.
Given $S^j$, the bound on $I_j$ is $\mu-e_j$. Specifying $a$ first
gives margin $\chi+d_j$. Specifying $b$ second gives
$\Delta+\epsilon+E_j-E_{j+1}-e_j$. The outer loss is at most $E_j$.
Substitution in the old row gives
\begin{equation}\label{eq:copybound}
 kE_j\le R_0-l\chi-r(\Delta+\epsilon)+rE_{j+1}+(f-l-r)d_j .
\end{equation}
We can set $r=0$ here by using an ordinary second specification
with margin zero. A signed second margin in \eqref{eq:copybound} is
permitted since the old row has no parent cost.

\key{Two copies for $\row W$}
Use \eqref{eq:copybound} for $j=2$ with $r=0$ and for $j=1$ with
the full row. This gives
\begin{align*}
 kE_2&\le R_0-l\chi+2(f-l)(\epsilon-e),\\
 (f-l-r)e&\le R_0-l\chi-r\Delta+(g+1-l-2r)\epsilon+r E_2 .
\end{align*}
Put $c_0=1+r/k$ and
\[
 U'=g+1-l-2r+2r(f-l)/k,\qquad Z'=f-l-r+2r(f-l)/k.
\]
Then $Z'e\le c_0(R_0-l\chi)-r\Delta+U'\epsilon$.
Check $Z'>0,U'\ge0$ and substitute this bound and
\eqref{eq:copies} in \eqref{eq:preform}. In order
$(f,g,l,r,o,\zeta)$ the new coefficients are
\begin{equation}\label{eq:W}
 \frac{Z'(a_1,d_1,L_1,N_1,O_1,z_s)
    +t(c_0 f+2U',c_0 g+U',r+U',c_0 l+U',c_0 o,c_0\zeta)}
       {Z'+tc_0}.
\end{equation}
The positive $m$ term in \eqref{eq:pre} is included in $z_s$.

\key{Four copies for $\row T$}
In this case $z_s=O_1=0$. By \eqref{eq:copybound} and
\eqref{eq:copies} we may successively use
\begin{equation}\label{eq:T}
\begin{aligned}
 kE_4&\le R_0-l\chi+4(f-l)(\epsilon-e),\\
 kE_3&\le R_0-l\chi-r(\Delta+\epsilon)+r E_4
                +3(f-l-r)(\epsilon-e),\\
 ke_2&\le R_0-l\chi-r(\Delta+\epsilon)+r E_3
                +2(g+1-l-r)(\epsilon-e).
\end{aligned}
\end{equation}
For the last line subtract $kd_2$.
Next apply \eqref{eq:preform} under $S_1$, taking $v$ to minimize
$e_2$. In that conditional graph, redrawing given $P_a$ produces a
fresh $S_2$, so the parent cost is
$I(P_v;S_2\mid S_1)=e_2-I(P_v;S_1)\le e_2-e$ by inclusion.
The conditional margin at $a$ is
$\chi+\epsilon-e\ge0$ and that at $b$ may have either sign. We get
\begin{equation}\label{eq:Tend}
\begin{split}
 H_0-\epsilon\le{}& a_1(\mu-e)-d_1(u-\epsilon)
             -L_1(\Delta+2\epsilon-E_2-e)\\
 &-N_1(\chi+\epsilon-e)+t(e_2-e).
\end{split}
\end{equation}
Here is a closed formula for $\row T'$. Put $v_0=r/k$, $h_*=L_1+t$ and
\[
 A_T=\frac{1+v_0+v_0^2}{k},\quad B_T=v_0(1+v_0),\quad
 C_T=\frac{2(g+1-l-r)+3v_0(f-l-r)+4v_0^2(f-l)}{k}.
\]
Successive substitution in \eqref{eq:T} gives
\[
 e_2\le A_T(R_0-l\chi)-B_T(\Delta+\epsilon)+C_T(\epsilon-e).
\]
The replacements are upper bounds because $r\ge0$ and
$g+1-l-r\ge0$. Replace $E_2$ by $e_2+2(\epsilon-e)$ in
\eqref{eq:Tend}, using $L_1\ge0$. The right side minus the left
side is now
\begin{align*}
 &a_1\mu-d_1u-H_0-L_1\Delta-N_1\chi+(d_1+1-N_1)\epsilon\\
 &\hspace{30mm}-(a_1+L_1-N_1+t)e+h_* e_2 .
\end{align*}
Insert the bound on $e_2$ and set
\[
 D_T=a_1+L_1-N_1+t+h_* C_T,\qquad
 j_T=d_1+1-N_1+h_*(C_T-B_T).
\]
Check $D_T>0$, $j_T\ge0$. Thus $D_T e$ is bounded by
\[
 (a_1+h_*A_T f)\mu-(d_1+h_*A_T g)u-(1+h_*A_T)H_0
 -(L_1+h_* B_T)\Delta-(N_1+h_* A_T l)\chi+j_T\epsilon .
\]
Use \eqref{eq:copies} for $\epsilon$, then insert this upper bound
for $e$ into the \emph{unconditioned} \eqref{eq:preform}, where
$t>0$. In the order $(f,g,l,r)$ the result before rounding is
\begin{equation}\label{eq:Tclosed}
 \frac{D_T(a_1,d_1,L_1,N_1)+t\big[(a_1,d_1,L_1,N_1)
    +h_*(A_T f,A_T g,B_T,A_T l)+j_T(2,1,1,1)\big]}
 {D_T+t(1+h_* A_T)} .
\end{equation}
The remaining two entries are zero. In particular, the first
round starts with $r=l=0$ in the old row. No step divides by
either of these entries.

\section{Changing a shared projection}\label{sec:change}
We derive an inequality with the cost of one specified parent and
then remove this cost. The original observation has centre $c$,
\[
 I(D;U)=0,\qquad H(N\mid U)=u,\qquad i=I(D;U,N).
\]
The tag can be constant. The new parent $(a;c',b)$ satisfies
$c\ne b$, and has cost $\rho=e(a;c',b)$. A fixed parent may have
the two specifications in \eqref{eq:slack}. A free parent will have
none. The new centre is $c'$.

\subsection{Two samples with a common observation}
For fixed $\kappa\ne0$ put $S=P_b$, $K=(U,N+\kappa D)$.
Draw samples 2 and 3 independently given $(S,K)$, and then 1 and
0 by the corner rule. Both $(D_j,U,N_j)$, $j=2,3$, have the
original law. For $F=(U,N_3)$ we have $t_0=i$ and
\[
 d=I(D_2;F,D_3\mid S)=I(D;K\mid S),\qquad
 \ell=I(D_2;D_3\mid S)\le d.
\]
Indeed $(F,D_3)$ determines $K$ and, given $(S,K)$, the two
samples are independent. Moreover $d\le\Gamma$, since at
$\alpha=\kappa/(c-b)$ the observation at $c$ is $K$ with
$\alpha S$ added to its second component.

For \eqref{eq:child} write $Q=P_{g',3}$, $V_1=P_{v,2}$ and put
\[
 \gamma=\kappa/(g'-b),\qquad W'=(U,N_3+\gamma Q)
                 =(U,N_3+\kappa D_3+\gamma S).
\]
Let $T=I(D_3;W')$, $\delta=I(D_3;W'\mid Q)$ and
$e_W=I(V_1;Q\mid W')$. Conditional on $S,W'$ the samples are
independent and identically distributed. Each has the same joint
law with $W'$ as in the single-sample construction.
Take $v,g'$ ordinary and avoid $c,b$ and $v=g'$.
Equation \eqref{eq:shift} gives
\[
 I(V_1;W')\ge T-\Gamma,\qquad
 I(Q;W')=T-\delta,\quad\delta\le i,\qquad d=T-I(S;W').
\]
Given $Q$, $F$ and $W'$ determine each other. Thus
\begin{equation}\label{eq:pairF}
\begin{aligned}
 H(V_1,Q\mid F)&=H(Q)-i+\delta+H(V_1)-I(V_1;W')-e_W\\
 &\le 2\mu-i-(e_W+T-\Gamma-i).
\end{aligned}
\end{equation}
For a second use of this pair, with $F$ omitted, note that
$I(D_2,D_3;W')=T+d-\ell$ by expanding first in $D_3$ and using
the equivalence with $K$ given $D_3$. Consequently
\begin{equation}\label{eq:pair0}
\begin{aligned}
 I(V_1;Q)-e_W&=I(V_1;W')+I(Q;W')-I(V_1,Q;W'),\\
 I(V_1;Q)-\ell&\ge e_W+T-2\Gamma-i .
\end{aligned}
\end{equation}
Indeed, for the second line, data processing bounds the last
term of the first line by $T+d-\ell$. Insert
$I(V_1;W')\ge T-\Gamma$ and $I(Q;W')\ge T-i$, then use $d\le\Gamma$.
The two estimates must use the same samples.

\subsection{The order of the averages}\label{sec:lottery}
Fix $\eps_0=10^{-20}$. Normalize the input centre to $c=0$ in type 0
by replacing $A$ by $P_c$, and to $c=1$ in type 1 by replacing $D$
by $cD$. Re-express positions in these coordinates. The observed
$P_c$ and the readout are unchanged. In type 1 the multiplier of
the difference is nonzero. Use the new difference for all samples
in this call.

Let $d_j>0$ be a translate of the output positions with fixed weights
$\pi_j$ from Lemma~\ref{lem:graphs}. For a positive rational column
parameter $\beta$ let $g'=c+\beta/d_j$. For the comparison use
$\alpha=\kappa f_{j\beta}$ and the following table.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Readout & $f_{j\beta}$ & $s_{\rm out}$\\
\midrule
$X=D$ & $1/(g'-b)$ & $-d_j/(\lambda\alpha\beta)$\\
$X=A$ & $g'/(g'-b)$ & $(d_j+\beta)/(\lambda\alpha\beta)$\\
\bottomrule
\end{tabular}
\end{center}
In both cases $W'=(U,N_3+\alpha P_{c,3}-X_3/(\lambda s_{\rm out}))$,
where $X_3$ is the readout of sample 3.
The columns form a translated ordinary set on the $Z_s$ side.
For each $s,\omega$, exclude columns for which a required $g'$ or
$v$ is singular or forbidden for some $j$. The random index $j$ is
independent of the samples. It is included in the conditioning on
the $Z_s$ side only, where the inner graph is $(P_{c,3},D_3/d_j)$,
with a translation of the intercept to match the columns.
This makes each column a genuine projection in the same conditional
graph. The index is absent on the $L$ side.

We choose a single law of $\kappa$ for all comparisons, including
all columns and the possible parents required at that step.
For a finite list of nonzero factors $f_i$, independent uniform
exponents in $\{0,\ldots,10^{20}-1\}$ give
$\kappa=\kappa_*\prod_i f_i^{n_i}$. Shifting one exponent shows
$\tv(\kappa f_i,\kappa)\le\eps_0$, where we denote distance of laws
by $\tv$. A positive integer $\kappa_*$ avoids all the finitely
many outer exceptions, including those for the shifts.
A law with extra affine invariance will be given in
\secref{sec:exchange}.

For comparison first take $\alpha$ distributed as $\kappa$,
independently of $j$. At fixed $\alpha$ choose the single maximizing
$\lambda(\alpha)$ in Lemma~\ref{lem:observation}. Then $s_{\rm out}$
is a nonconstant affine image of $d_j$. The weighted lower bound
applies. Return to $\alpha=\kappa f_{j\beta}$ with the same rule
$\lambda(\alpha)$, extending it on the finite shifted set if needed.
At each fixed $j$ the function being compared is a mutual information
in $[0,u]$. The law of the unshifted single sample is independent
of $\kappa$. Hence every column satisfies
\begin{equation}\label{eq:avgT}
 \E T\ge F_0-x\Gamma+yi,\qquad
 F_0=(1-z)H_0-(y+\eps_0)u-zm .
\end{equation}
The expectation uses $\kappa$ and $j$. The actual samples 2,3
were drawn using the original shared $K$ throughout.

\subsection{A fixed parent and a free parent}\label{sec:fixed}
With a fixed parent we use only $e_W\ge0$. With a free parent
we use an already established inequality for a specified triple,
of the form
\begin{equation}\label{eq:aux}
 H_0\le a_1\mu-d_1u+Z_mm-L_1\Delta-N_1\chi+t e(a;c',b),
 \qquad t>0 .
\end{equation}
This time the coefficients denote the result of the fixed-parent
rule below. Apply it under $W'$ to the parent $(b;v,g')$.
Conditional independence given $S,W'$ makes its cost exactly $e_W$.
Use $\chi=0$ there. By \eqref{eq:shift} the ordinary upper bound
is $\mu+\Gamma-T$ and the margin at $g'$ is at least
$\Gamma-\delta\ge\Gamma-i$, which may be negative. The shared
position $b$ and $v$ obey the ordinary bound. Exclude $c,g'$.
Redrawing the outside costs at most $T$. Thus
\begin{equation}\label{eq:eW}
 te_W\ge H_0-a_1\mu+d_1u-Z_mm+(a_1-d_1-1)T
                   -(a_1-L_1)\Gamma-L_1i .
\end{equation}
Use the following parameters, where $R_c,I_c$ denote coefficients
and are unrelated to the input set of slopes.
\begin{equation}\label{eq:prices}
\begin{array}{c|cc}
 &\text{fixed}&\text{free}\\ \hline
 t &1&t\text{ from \eqref{eq:aux}}\\
 M_* &1&t+a_1-d_1-1\\
 R_c&2+x&2t+a_1-L_1+M_*x\\
 I_c&1-y&t+L_1-M_*y\\
 D_*&F_0&H_0-a_1\mu+d_1u-Z_mm+M_* F_0
\end{array}
\end{equation}
We require $M_*>0$. Combining \eqref{eq:avgT} with either
$e_W\ge0$ or \eqref{eq:eW} gives, in every column,
\[
 t\E(e_W+T-2\Gamma-i)\ge D_*-R_c\Gamma-I_ci .
\]
Include the lottery value $\kappa$ in $F$ and let
$i',\Gamma'$ refer to the new observation $(D_0,F,D_3)$ at $c'$.
In \eqref{eq:pairF} the joint entropy controls the pair $(Q,Z_s)$
by \eqref{eq:child}. Subtract $H(Z_s\mid F)$, averaging over the
independent column index as above. Thus we can use
$\DD=\Gamma+(D_*-R_c\Gamma-I_ci)/t$ in \eqref{eq:corner}.
With $\eta=t/J$ we obtain for $0\le r_*\le\min(J,V)$
\begin{equation}\label{eq:parent}
 \Gamma'-r_*i'\le G+(V-r_*)\rho
       -(D_*-R_c\Gamma-I_ci)/\eta-r_*\Gamma .
\end{equation}
Here $H(Z_s\mid F,j)=H(Z_s\mid F)$ and
$H(D_3/d_j\mid F,Z_s,j)=H(D_3\mid F,Z_s)$ by independence.
The discarded amount is
$(V-r_*)(\rho+\bar d-i')+(J-r_*)(\Gamma-\bar d)\ge0$,
where a bar denotes the average over $\kappa$.

\key{Terminal comparison without a sample}
Use a terminal row $f\mu-gu+z_0m-l\Delta$ on the original readout.
For the new observation $u-H(D_3\mid F)=i$ because
$\kappa$ is independent of the marginal of sample 3. We do not
assume $F$ independent of $D_0$. With $q=1-p$,
Lemma~\ref{lem:observation} and \eqref{eq:shift} at the same
maximizing position give
\[
 H_0-q(u-i-i'+\Gamma')\le T_1,\qquad
 kT_1\le f\mu-gu-H_0+z_0m+f\Gamma'-l\Delta .
\]
The new observation centre and the maximizing shifted centre
both avoid $b$ when specified. The position $a$ of the second
specification can be excluded. This proves
$\Gamma'-r_*i'\ge H_*+r_*i$ with
\begin{equation}\label{eq:term}
 r_*=\frac{kq}{f+kq},\qquad
 H_*=\frac{(1+k)H_0-f\mu+(g-kq)u-z_0m+l\Delta}{f+kq}.
\end{equation}
By \eqref{eq:parent}, with $A_*=R_c-\eta r_*$,
$B_*=I_c-\eta r_*$,
\begin{equation}\label{eq:lower}
 A_*\Gamma+B_*i\ge D_*+\eta(H_*-G)-\eta(V-r_*)\rho.
\end{equation}

\key{Fixed-parent rule}
Start with the ordinary coupling at this very parent, with the
tag empty, $c=c'$, $i=\rho$ and $\Gamma\le G+V\rho$. For
$A_*,B_*>0$, \eqref{eq:lower} yields
\begin{equation}\label{eq:fixed}
 (A_*+\eta)G+[A_*V+B_*+\eta(V-r_*)]\rho\ge D_*+\eta H_* .
\end{equation}
Solve for $H_0$ to get \eqref{eq:aux}. No replacement of a parent
position has been made. In particular the corner estimates at $b$,
\eqref{eq:pairF} using ordinary $v,g'$, and the terminal evaluation
all hold for either sign of $\Delta$ and $\chi\ge0$. This justifies
the signed use in \eqref{eq:eW}.

\subsection{Eliminating a free parent}\label{sec:free}
In the basic free update the input tag is empty and $l=0$ at the
terminal. Suppose $A_*,B_*>0$, $0<r_*<\min(J,V)$ and
$A_*(J-V)>B_*$. Assume a lower bound
$A_*\Gamma+B_*i\ge L_{\rm old}$ for every admissible input.
At an ordinary minimizing corner, \eqref{eq:ordinary} gives
\[
 [A_*(J-V)-B_*]\rho\le A_*G-L_{\rm old}.
\]
Use this parent in \eqref{eq:lower} for the input to be estimated.
We have the next universal lower bound
\begin{equation}\label{eq:recur}
 L_{\rm new}=X_*-\lambda_*(Y_*-L_{\rm old}),\quad
 \begin{cases}
 X_*=D_*+\eta(H_*-G),\\
 Y_*=A_*G,\\
 \lambda_*=\eta(V-r_*)/[A_*(J-V)-B_*].
 \end{cases}
\end{equation}
The upper bound on $\rho$ uses the old statement only. The ranges
needed for the new statement may be larger. In particular we can
choose a new parent at each invocation.

Starting from zero, after twenty steps $L_{20}=S_{20}X_*-
(S_{21}-1)Y_*$ where $S_j=\sum_{h=0}^{j-1}\lambda_*^h$.
One last ordinary minimizing corner gives $Y_*\ge L_{20}$.
For $0<\lambda_*\le1/10$, $S_{20}/S_{21}\ge s_0=1-10^{-20}$.
If $X_*<0$ use $Y_*\ge0$ from \eqref{eq:ordinary}. In either case
we may use $Y_*\ge s_0 X_*$, or
\begin{equation}\label{eq:free}
 (A_*+s_0\eta)G\ge s_0(D_*+\eta H_*).
\end{equation}
Solving for $H_0$ produces the basic free row.

\section{Two exchanges of the shared position}\label{sec:exchange}
We now strengthen the free rule by using both \eqref{eq:pairF}
and \eqref{eq:pair0} and a sample at the terminal. We use only
ordinary parents in this section. The input tag $U$ is allowed,
with $I(D;U)=0$ and $H(N\mid U)=u$.

\subsection{Finite averaging}
For an integer $P\ge2000$ prescribe at most $P$ forbidden rational
values. Consider laws on nonzero rationals avoiding them, supported
in $\HH(\A^{\circ4}(P))$, and within total variation $\eps_0$ of
their pushforwards by every map $\omega\mapsto a\omega+b$ with
$a\ne0$, $a,b\in\HH(P)$. The following construction also applies
when the list of maps and the number of exclusions are enlarged
beforehand by increasing $P$.

\begin{lemma}\label{lem:affine}
The class of laws just described is nonempty and compact.
\end{lemma}
\begin{proof}
List the maps as $(a_j,b_j)_{j\le m'}$, $m'\le(2P+1)^4$, and
put $n=2\cdot10^{20}$. Independently and uniformly choose
$e_j\in\{0,\ldots,n-1\}$ and set $D'=\prod_j a_j^{e_j}$.
For every $j$ and every possible value $d$ of $D'$ take
independent uniform $k_{j,d}$ in the same range, independently of $D'$.
Use
\[
 B'=T_0+\sum_{j,d}\frac{b_jk_{j,d}}{a_jd},\qquad \omega=D'B'.
\]
Conditional on $D'=d$, translation by $b_j$ in $a_jdB'$
costs at most $1/n$ by shifting $k_{j,d}$. The change from $D'$
to $a_jD'$ costs at most $1/n$ by shifting $e_j$. This proves
the total variation assertion. Each configuration and forbidden
value, including zero, excludes at most one integer $T_0$.
Choose it positive and at most $(P+1)n^{m'+m'n^{m'}}+1$.
The height of $D'$ is at most $P^{m'n}$. With $h=m'n^{m'}$,
the sum defining $B'$ has height at most
$(T_0+h+1)(nP^{2+m'n})^h$, by multiplying the denominators.
These bounds give the asserted support height. For example
$m',n,P^{m'n},n^{m'}\le\A(P)$, $h\le\A^{\circ2}(P)$ and the
last products are bounded by $\A^{\circ4}(P)$.
The class is closed in a finite simplex.
\end{proof}

Let $\whG$ be the maximum of the mean of
$\gamma(\omega)=I(D;U,P_c+\omega N)$ over this class, and take
the range of $\Gamma$ to include it. The induction below is uniform
in the forbidden list. In the comparison in \secref{sec:lottery}
we may use a law of $\omega=1/\kappa$ with higher precision in the
sense of more affine maps and exclusions. For clarity, when a larger
support is needed we take the support bound in the definition of
$\whG$ to be the \emph{full multiplier range of the current statement}.
It is at least $\A^{\circ4}(P)$ and is specified before the input law.
The invariance and exclusion requirements remain the original ones.
Thus the new law is in the class over which the maximum was taken.
It includes comparisons $\omega\mapsto\omega/f_{j\beta}$.
Use $-x\theta$ in \eqref{eq:observation} before replacing its
mean by $-x\whG$. Returning to the actual law still costs only
$\eps_0 u$ per column. This improves \eqref{eq:avgT} by
$x(\Gamma-\whG)$. If $M_*x\ge7$ we retain seven units of that
gain after multiplying by $M_*$.

\subsection{Two simultaneous consequences}
Write $K_0$ for the drawn multiplier $\kappa$ and take
\[
 F^{(0)}=K_0,\quad F^{(1)}=(K_0,U,N_3),\quad
 i_j=I(D_0;F^{(j)},D_3),\quad j_1=I(D_0;F^{(1)}).
\]
Let $\Gamma_j=\max_\omega I(D_0;F^{(j)},P_{c',0}+\omega D_3)$.
The zeroth coupling qualifies as an input, since $K_0$ is independent
of the marginal of sample 0 and $H(D_3\mid K_0)=u$.
For the first coupling $H(D_3\mid F^{(1)})=u-i$.
Put
\begin{equation}\label{eq:calP}
 \mathcal P(\rho)=G+V\rho+
       \big((R_c-7)\Gamma+7\whG+I_ci-D_*\big)/\eta .
\end{equation}
Equation \eqref{eq:parent} with the gain gives the second of
\begin{equation}\label{eq:both}
 \Gamma_0\le\mathcal P(\rho),\qquad
 \Gamma_1-r i_1\le\mathcal P(\rho)-r(\rho+\Gamma)
          \quad(0\le r\le\min(J,V)).
\end{equation}
For the first, use \eqref{eq:pair0} under $K_0$. The corner now has
$d=\bar\ell$, $i_0\le\rho+\bar\ell$, and admits
\[
 \DD=\bar\ell+
 [D_*-(R_c-7)\Gamma-7\whG-I_ci]/t .
\]
The $\bar\ell$ terms cancel in \eqref{eq:corner}.
Both inequalities refer to the same lottery and the same sample law.

\subsection{How to fix the last endpoint}
Fix the graphs and bounds. Assume uniformly over centres,
admissible tags and noises as above, and all allowed exclusions, that
\begin{equation}\label{eq:induction}
 (A_*-7)\Gamma+7\whG+B_*i\ge L_{\rm old},
 \qquad A_*\ge7,\quad B_*>0,\quad A_*(J-V)-B_*\ge7J .
\end{equation}
Write $E_*=A_*G-L_{\rm old}$. In the following applications the
observations have the ordinary law of the corner, with empty tag,
and a rescaled noise. We first find a parent for use later, without
drawing the samples in \eqref{eq:both}.

Choose an ordinary minimizing parent $(a_0;c_0,w)$ as in
\eqref{eq:ordinary}, with cost $\rho_0$. With noise $wD_3$ at
$c_0$, $i=\rho_0$ and $\Gamma\le G-(J-V)\rho_0$.
For this same parent take a maximizing law for $\whG$ and draw
$\omega$ independently of the ordinary corner, including its
common condition. Choose the forbidden list to avoid all inadmissible
children described in \secref{sec:budget}. The preceding pointwise upper bound
was proved with the multipliers $w\omega$ for every $\omega$ in
the old range, which are nonzero since $w\ne0$. The maximizing law here is for $\omega$ itself. For $s\ne0,-1$ and $t_1\ne0,1$ put
\[
 g'=w[1+\omega(1+1/s)t_1],\qquad
 v=w+(a_0-w)t_1/(t_1-1).
\]
Here
$Z_s=(1-1/t_1)P_{v,2}+P_{g',3}/t_1$.
For fixed $s$, under $(\omega,Z_s)$ use as inner coordinates
$(P_{w,3},\omega w(1+1/s)D_3)$ in the first row of the corner.
The new inner projection at $t_1$ is $P_{g',3}$ and the outer
coordinates can be rescaled together. Hence the bound required
in Lemma~\ref{lem:corner} holds with $\DD$ the minimum over
$s,t_1$ of $\E e(w;v,g')$. Indeed, averaging the joint entropy
of the two displayed projections gives the conditional bound
$2\mu-\DD-H(Z_s\mid\omega)$ for \emph{each} admissible $t_1$.
In the second row the position $c_0+(c_0-a_0)s$ is independent
of $\omega$. Thus the maximum in that row is taken after averaging.
More explicitly, adjoin $\omega$ to the common condition and set
$F$ empty in the corner. The cost $i'$ is still $\rho_0$ and $d=0$.
For the first row the difference coordinate has a multiplier known
given $(s,\omega)$, and
\[
 H(P_{g',3}\mid Z_s,\omega)
 \le H(P_{v,2},P_{g',3}\mid\omega)-H(Z_s\mid\omega)
 \le 2\mu-\E e(w;v,g')-H(Z_s\mid\omega).
\]
The left side of \eqref{eq:corner} is the mean defining $\whG$.
Choose a minimizing pair $s,t_1$ for the child cost, retaining
this law of $\omega$. In particular $v$ is fixed across the draw.
With $\rho_1=\E e(w;v,g')$, the corner and \eqref{eq:induction} give
\begin{align*}
 \whG&\le G+V\rho_0-J\rho_1,\\
 7J\rho_1&\le E_*-[A_*(J-V)-B_*-7J]\rho_0\le E_* .
\end{align*}

Indeed, the coefficient of $\rho_0$ on inserting the two upper
bounds in the old lower bound is
$-(A_*-7)(J-V)+7V+B_*=-[A_*(J-V)-B_*-7J]$.
This also proves $E_*\ge0$.

For each resulting $(w;v,g')$ use \eqref{eq:induction} with noise
$g'D_3$ and $\Gamma\le G+V e(w;v,g')$. Draw $\omega'$ from a new
maximizing law given $g'$. For the second exchange set
\begin{equation}\label{eq:b}
 t_2=1+(w-g')\tau/w,\quad a=g'[1+\omega'(1+1/s_2)t_2],
 \quad b=g'+(w-g')t_2/(t_2-1)=w+w/\tau .
\end{equation}
Use nonzero $\tau$ and exclude $t_2=0,1$ and $s_2=0,-1$.
Although $t_2$ depends on $g'$, a \emph{common} position $\tau$
is available. Indeed for $\lambda'=\omega'g'(1+1/s_2)$ the
inner coordinates given $Z_{s_2}$ and both draws are
\[
 (P_{g',3}+\lambda'D_3,\ \lambda'(w-g')D_3/w).
\]
Their projection at $\tau$ is $P_{a,3}$. The other projection
in \eqref{eq:child} is $P_{b,2}$. The second row uses
$v+(v-w)s_2$, also common. In fact $t_2-1=(w-g')\tau/w$,
so substituting $t_2$ into the formula for $b$ cancels $g'$.
There is no dependence on the draws in either $b$ or the
second-row position at fixed $s_2,\tau$.

For precision, write $q_{g'}=e(w;v,g')$ and denote the old
maxima for each such parent by $\Gamma(g'),\whG(g')$. At this
stage the common condition includes both draws, the second made
with its prescribed kernel given $g'$. Conditional on the draws
use fresh samples with the ordinary parent law. Then $d=0$,
$i'=\E q_{g'}=\rho_1$. For every common $s_2,\tau$, the same
joint-entropy argument for $(P_{b,2},P_{a,3})$ saves
$\E e(g';b,a)$ after averaging. The second row is evaluated
with the same condition including both draws. Take the minimum
of this mean saving over the common lists, obtaining $\rho_2$
by symmetry of the endpoints. The pointwise ordinary bound
and this averaged corner give, respectively,
\[
 \Gamma(g')\le G+Vq_{g'},\qquad
 \E\whG(g')\le G+V\rho_1-J\rho_2 .
\]
Here $G$ is unchanged because each marginal graph has the old law
at every draw. Average the old lower bound over $g'$ to get
\[
 L_{\rm old}\le (A_*-7)(G+V\rho_1)+7(G+V\rho_1-J\rho_2)+B_*\rho_1 .
\]
Using $\rho_1\le E_* /(7J)$ gives
\begin{equation}\label{eq:second}
\begin{aligned}
 \rho_2&=\E e(g';a,b),\qquad 7J\rho_2\le E_*+(A_*V+B_*)\rho_1,\\
 \rho_2&\le C_2 E_*,\qquad C_2=(7J+A_*V+B_*)/(7J)^2.
\end{aligned}
\end{equation}
In particular $b$ is fixed. See \secref{sec:budget} for the common exclusions.

\subsection{What the tag alone reveals}
Now apply \eqref{eq:both} to the input being estimated, with
parents $(g';a,b)$, using a single multiplier lottery valid for
all these parents. Thus the law through samples 2 and 3 and the
tag $F^{(1)}$ is independent of $g',a$. In detail, $b$ was
fixed by choosing a single $\tau$. Draw $K_0$ independently
of both exchange draws and of the common condition. The kernel
that makes samples 2 and 3 uses $b,K_0$ and the original input
law, with no reference to either exchange draw. Redraw 1 from $P_{g',2}$
and 0 from $P_{a,1}$. Bars now average also over the exchange
draws, with information quantities always conditional on those
draws. We have
\begin{equation}\label{eq:tag2}
 \begin{aligned}
 d_2=I(D_2;F^{(1)})&=I(D_2;U,N_3\mid K_0)
 \le I(D_2,D_3;U,N_3\mid K_0)\\
 &=i+\bar d-\bar\ell\le i+\Gamma+\rho_2-\overline{i_0}.
\end{aligned}
\end{equation}
To justify the equality, for each fixed multiplier,
$S$ is a function of $D_3$. Conditional on $S$ the information in
$(D_3,U,N_3)$ about $D_2$ is $d$ and that in $D_3$ alone is
$\ell$. Their difference gives
$I(D_2;U,N_3\mid D_3,K_0)=\bar d-\bar\ell$ after averaging.
The first term in the expansion in $D_3,D_2$ equals
$I(D_3;U,N_3\mid K_0)=i$. For the last inequality use
$\bar d\le\Gamma$ and $\overline{i_0}\le\rho_2+\bar\ell$. Each single marginal is independent of
$K_0$. The pair need not be, which is why the middle information
in \eqref{eq:tag2} is conditional on $K_0$.

Take an ordinary row $(f_b,g_b,z_b)$ for the input readout and set
\[
 p_b=(g_b+1)/f_b,\quad
 d_b=(f_b\mu-g_bu-H_0+z_bm)/f_b+\eps_0 u,\qquad
 D_b=(1+p_b)d_b .
\]
Let $d_1=\E I(P_{g',2};F^{(1)})=\E I(D_1;F^{(1)})$ by the redraw.
Put $k_1=(1+1/s)t_1$. Replacing $g'$ by $rg'$ is the change
$\omega\mapsto r\omega+(r-1)/k_1$. By finite averaging, every
required ordinary $r\ne0$ satisfies
\[
 \E H(P_{rg',2}\mid F^{(1)})\le\mu-d_1+\eps_0u .
\]
The function of $\omega$ being compared uses one fixed law of
$(D_2,F^{(1)})$ and lies in $[0,u]$, even at positions outside
the original list. Use the row under the tag and the draws with
inner graph $(A_2,g'D_2)$. For type 0 multiply both outer coordinates
by $g'$, and for type 1 keep them unchanged. The outer loss is at
most $d_2$ by \eqref{eq:loss}, the inner difference has entropy
$u-d_2$, and hence
\[
 H_0-d_2\le f_b(\mu-d_1+\eps_0u)-g_b(u-d_2)+z_bm .
\]
This gives $d_1\le d_b+p_bd_2$. In this calculation the mean at
$r=1$ is at most $\mu-d_1$, since $g'$ itself was chosen ordinary.
For every other required $r$ we used the elementary estimate
$|\int f\,dP-\int f\,dQ|\le u\,\tv(P,Q)$ for $0\le f\le u$,
obtained by summing the positive and negative parts of $P-Q$.
The compared function is the entropy conditional on the tag
at a \emph{fixed} position, averaged over the original common
condition. No bound by $\mu$ is needed at the shifted positions.
For fixed $g'$ the law of sample 1 with the tag is independent of
$\omega'$. Use the second affine comparison with
$k_2=(1+1/s_2)t_2$, replacing $a$ by $ra$. Conditional on $g'$ the same argument applies to the function
at $g'(1+k_2\omega')$ and the map
$\omega'\mapsto r\omega'+(r-1)/k_2$. The averaged projection
bound is $\mu-\overline{j_1}+\eps_0 u$. Indeed the redraw of
sample 0 preserves $P_{a,1}$ and uses no other tag information,
so $\E I(P_{a,1};F^{(1)})=\overline{j_1}$. Similarly the redraw
of sample 1 gives the displayed equality defining $d_1$. With
$(A_1,aD_1)$ and the same type-dependent outer scaling, the row
therefore gives
\[
 H_0-d_1\le f_b(\mu-\overline{j_1}+\eps_0u)-g_b(u-d_1)+z_bm .
\]
Combine the two row inequalities and \eqref{eq:tag2} to obtain
\begin{equation}\label{eq:tag}
 \overline{j_1}\le d_b+p_b d_1
 \le D_b+p_b^2(i+\Gamma+\rho_2-\overline{i_0}).
\end{equation}
This controls the tag alone. It makes no assertion of this form
about $\overline{i_1}$, which also includes $D_3$.

\subsection{Terminal sample and closure}
Use the ordinary output in Lemma~\ref{lem:observation} with a
terminal sample, giving $x',y',z'$. Use the terminal row
$(f,g,z_0)$, $k=f-g-1$. For the first coupling, $t_0=i$,
$j_Y\le j_1$ and $y'-x'-z'\ge0$. The lower estimate for $T_1$
is now
\[
 (1-z')H_0-y'u-z'm-x'\Gamma_1+y'(i+i_1)-(y'-x'-z')j_1 .
\]
The upper estimate preceding \eqref{eq:term} still holds with
$l=0$. Thus
\begin{equation}\label{eq:exchange}
\begin{aligned}
 S_*&=f+kx',\quad r_y=ky'/S_*,\quad b'=k(y'-x'-z')/S_*,\\
 H'&=\{H_0-f\mu+gu-z_0m+k[(1-z')H_0-y'u-z'm]\}/S_*,\\
 \Gamma_1-r_y i_1&\ge H'+r_y i-b'j_1 .
\end{aligned}
\end{equation}
Put $b_*=b'p_b^2$, $r_*=r_y-b_*$ and $H_{**}=H'-b'D_b$.
Use \eqref{eq:both} and \eqref{eq:exchange} separately at each
final parent. The terminal maximization takes place after averaging
over its tag (including $K_0$), with this parent fixed. The same
range covers the terminal and the old lower bound. We obtain
\[
 \mathcal P(\rho)\ge H'+r_y(i+\Gamma+\rho)-b'j_1,\qquad
 L_{\rm old}\le (A_*-7)\Gamma_0+7\whG_0+B_*i_0
 \le A_*\mathcal P(\rho)+B_*i_0 .
\]
In the second inequality the old statement applies because
$F^{(0)}$ is independent of $D_0$ and $H(D_3\mid F^{(0)})=u$.
Now average over the final parents. The function $\mathcal P$ is
affine in $\rho$, so \eqref{eq:tag} gives
\[
 \mathcal P(\rho_2)\ge H_{**}+r_*(i+\Gamma+\rho_2)+b_*\overline{i_0},
 \qquad A_*\mathcal P(\rho_2)\ge L_{\rm old}-B_*\overline{i_0}.
\]
Use weights $\theta,1-\theta$ after dividing the second inequality
by $A_*$. Choose
\[
 A_*=R_c-\eta\theta r_*,\quad B_*=I_c-\eta\theta r_* .
\]
Starting at $\theta=0$, compute $A_*,B_*$ and replace $\theta$ by
$B_* /(B_*+b_* A_*)$ three times, then recompute $A_*,B_*$.
Check \eqref{eq:induction}'s coefficient conditions as well as
\begin{equation}\label{eq:guards}
 0<r_*\le r_y<\min(J,V),\quad M_*x\ge7,\quad
 0<\theta\le1,\quad \theta b_* A_*\ge(1-\theta)B_* .
\end{equation}
The last condition allows the term in $\overline{i_0}$ to be dropped.
Indeed its coefficient on the right is
$\theta b_*-(1-\theta)B_*/A_*\ge0$. On substituting
\eqref{eq:calP} and multiplying by $\eta$ the remaining inequality is
\begin{align*}
 (A_*-7)\Gamma+7\whG+B_*i
 &\ge D_*+\eta\theta(H_{**}-G)
 +\eta(1-\theta)(L_{\rm old}/A_*-G)\\
 &\hspace{10mm}-\eta(V-\theta r_*)\rho_2 .
\end{align*}
The parent coefficient is nonpositive. Substitute
$\rho_2\le C_2(A_*G-L_{\rm old})$ from \eqref{eq:second}.
This proves \eqref{eq:induction} with $L_{\rm new}$ in place of
$L_{\rm old}$, by the same recurrence \eqref{eq:recur} with
\begin{equation}\label{eq:improved}
 X_*=D_*+\eta\theta(H_{**}-G),\qquad
 \lambda_*=\eta[(1-\theta)/A_*+(V-\theta r_*)C_2].
\end{equation}
The initial bound zero holds by nonnegativity. For the final
ordinary corner use $\whG\le\Gamma$ and \eqref{eq:induction}.
Exactly the twenty-step argument of \secref{sec:free} gives
\eqref{eq:free} with $\eta,H_*$ replaced there by
$\eta\theta,H_{**}$, provided $0<\lambda_*\le1/10$.
In detail, the final ordinary upper bound gives
$L_{20}\le Y_*-[A_*(J-V)-B_*]\rho\le Y_*$. Hence
$S_{21}Y_*\ge S_{20}X_*$. Since $1-S_{20}/S_{21}
=\lambda_*^{20}/S_{21}\le10^{-20}$ and $Y_*\ge0$, this implies
$Y_*\ge s_0 X_*$ for either sign of $X_*$. These are finite steps
with fixed numerical coefficients. No joint optimizer for two
different maxima, nor any limiting law, is required.

\section{Exact rational certificate}\label{sec:certificate}
Here are complete instructions for the finite calculation. All formulae
in this section use rational arithmetic. A convenient implementation
stores a linear form as its vector of coefficients. To solve $F\ge0$
for $H_0$, check $[H_0]F<0$, remove this term and divide the remaining
vector by $-[H_0]F$. No estimate of any entropy is needed.

\subsection{Conventions}
Set $S=10^{18}$. Write $\dn{x}=\lfloor Sx\rfloor/S$ and
$\up{x}=-\dn{-x}$. Starting with $4\mu-u$ for
$\row U,\row V,\row C,\row T,\row W$, use the following rules.
\begin{enumerate}
\item Store ordinary rows in order $(B,C,z)$, specified rows in order
$(f,g,l,r,o,\zeta)$, and $\row E$ in order $(B,C,z,\mathcal K)$.
Absent coefficients are zero. On completing any such row round the
coefficient of $\mu$ and that of $m$ up, and the magnitudes of all
subtracted coefficients down. Do this first on nonnegative margins
and then use the signed extension. For extracted sample pairs round
$K$ down, $L$ up. The ordinary pairs \eqref{eq:basic} and auxiliary
rows \eqref{eq:aux} are kept exact.
\item At the start of each round compute $p=d_0/a_0$ by
\eqref{eq:cornercoeff} at $(\row U,\row V,0)$, without specifications.
Keep it throughout this round. In sample evaluations a dash means
$\sigma=\tau=0$. Use $q=1-p$ in all observations except the
construction of $\row E,\row W'$, where $q=1-p_\circ$ from the old
$\row W$. This change affects $x,y,z$, never the pair $(K,L)$.
\item First compute $\row E$ by \eqref{eq:E} at length 15.
Compute $\row T'$ by \eqref{eq:pre}--\eqref{eq:Tclosed} with the
old $\row T$, the new $\row E$, no sample and four copies.
Compute $\row W'$ by \eqref{eq:pre}--\eqref{eq:W} with old $\row W$,
the new $\row E$ and ordinary length 18 at the current $p$.
Then use Table~\ref{tab:base} in order. A fixed row uses
\eqref{eq:fixed} and keeps the first inner margin of its terminal
as in \eqref{eq:term}. The second inner and outer margins of that
terminal are unused. Its $m$ coefficient is retained.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{One round. The observation length is for \eqref{eq:avgT}.
The terminal column names a row, not a length.}\label{tab:base}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Result & $Z_s$ side & $L$ side & Terminal & $\nu$ & Length & Auxiliary\\
\midrule
$\row X_0$ & $\row E$ & $\row W'$ & $\row W'$ & 0 & -- & --\\
$\row X_A$ & $\row E$ & $\row T'$ & $\row T'$ & 1 & 37 & --\\
$\row X_B$ & $\row E$ & $\row W'$ & $\row W'$ & 0 & 26 & --\\
\midrule
$\row C'$ & $\row U$ & $\row V$ & $\row C$ & 0 & -- & $\row X_0$\\
$\row U'$ & $\row U$ & $\row C$ & $\row C$ & 1 & 16 & $\row X_A$\\
$\row V'$ & $\row U'$ & $\row V$ & $\row V$ & 0 & 10 & $\row X_B$\\
\bottomrule
\end{tabular}
\end{table}

\key{Readout induction}
The $Z_s$ side always takes type 0. The $L$ side takes type 1
for $\nu=0$ and type 0 for $\nu=1$. The terminal and tag row take
the readout of the original outer graph. In particular the fixed
$\row E,\row W'$ constructions give both types, since their $L$
side constructs its own type 1 outer graph, and the terminal
$\row W'$ has both types. The construction of $\row W'$ used only
\eqref{eq:loss} for this choice. Thus $\row C'$ uses $\row V$ at
type 1 and ends with the old $\row C$ of either type. Likewise
$\row V'$ uses the old $\row V$ both as type 1 and as the terminal
of the required type. The feedback in $\row U'$ uses $\row C$
of type 0 twice. Its fixed $\row E,\row T'$ construction needs only
type 0. This proves by induction the simultaneous validity of
$\row C,\row V$ for \emph{both} types. It also explains why one
cannot simply assign a unique type to each of those two rows.
No positive $m$ coefficient is suppressed.

\subsection{First 24 rounds}
For rounds 1 through 16 all sample lengths use \eqref{eq:basic}
at the current $p$. All terminals have no sample and all three
free rows use \eqref{eq:free} in its basic form. Replace the five
rows simultaneously by the primed rows after each round.
The first checkpoint, recomputing $p$ at the end, is
\[
 1/p_{16}=
 \frac{4238730403332108247858805231549017515127}
 {2534869878045725974605328902763319811484}.
\]
For the next eight rounds, prepare a table \emph{once}.
Use $p_0=299/500<p_{16}$ and the rounded $\row E$ computed from
the round-16 rows by \eqref{eq:E} at ordinary length 15 with $p_{16}$.
Use Lemma~\ref{lem:nested} and its extraction rule for
$n=10,15,16,22,26,31,37$ with the ordinary choice for $(P,Q)$.
The two ordinary pairs within the lemma use $p_0$. To distinguish
the two tables, in this first one
$S(K_{15},L_{15})=(15488374467998947179,142159556113068362060)$.
For rounds 17 through 24 use this table for all sample lengths
except $\row W'$ (still ordinary length 18 with the current $p$).
The fixed rows and $\row C'$ still have no terminal sample.
For $\row U',\row V'$ use the exchange rule, with terminal lengths
31 and 22 and tag rows old $\row U,\row V$, respectively.
No $\row E$ newly computed during the eight rounds replaces the
one used in preparing the table. The next checkpoint is
\begin{equation}\label{eq:r24}
 1/p_{24}=
 \frac{1412672495568861107262291325680414583188}
 {844814577530976187790349779746822020571}
 <1.672168702033392287 .
\end{equation}

\begin{table}[htbp]
\centering
\caption{Round 24. All entries are multiplied by $S$. The two
panels give $(f,g,\zeta)$ and $(l,r,o)$ for the specified rows.
Store them in order $(f,g,l,r,o,\zeta)$.}\label{tab:checkpoint}
\small
\begin{tabular}{@{}crrr@{}}
\toprule
Row & $B$ or $f$& $C$ or $g$ & $z$ or $\zeta$\\
\midrule
$\row U$ &46837126235088288412&27588839507470779937&2194869437463286\\
$\row V$ &51553471767266708574&30430673515839962938&5583191903903664\\
$\row C$ &52741139279380193536&31137595885095284924&151046010504\\
$\row T$ &61703011274009546434&36179478818174503706&0\\
$\row W$ &67824722450041915768&39872722402557345992&2057785080649206\\
\midrule
Row & $l$ & $r$ & $o$\\
\midrule
$\row T$ &17275667258516716564&5845769945261797640&0\\
$\row W$ &18375924181518428916&6505384345075946683&271490058770035218\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The shorter calls and the two branches}
Freeze the five rows of Table~\ref{tab:checkpoint} and $p=p_{24}$.
Use $p_0=\dn{p}=598025784589783903/S$. Recompute $\row E_0$
with ordinary length 15 at $p$ using \eqref{eq:E}.
For $n=2,3,\ldots,36$, in that order, use \eqref{eq:nest} and
\eqref{eq:last} with this $\row E_0$. In the second line of
\eqref{eq:nest}, take the already rounded pair at $n+1-k$ for
$k>1$. The third line always uses \eqref{eq:basic} at $p_0$.
For instance the first and last extracted pairs, multiplied by $S$, are
\[
\begin{aligned}
 S(K_2,L_2)&=(2472284365239574758,5744546326021143442),\\
 S(K_{36},L_{36})&=(36485634889136666218,719368991671218659207).
\end{aligned}
\]
Use the new table at length 16 in \eqref{eq:E} to obtain $\row E$.
Here are the two checkpoints in order $(B,C,z,\mathcal K)$.
\[
\begin{array}{c@{\quad}rr}
 & SB & SC\\
 \row E_0 &50698934621515862661 &29902401691588497869\\
 \row E &50740779267956174014 &29927251905145767624\\[2pt]
 & Sz & S\mathcal K\\
 \row E_0 &2749596397686688 &261033296540721488\\
 \row E &2450448982764927 &260955423225041097
\end{array}
\]
Use \eqref{eq:fixed} with $(\row E,\row T,1)$ at observation
length 36 and $(\row E,\row W,0)$ at length 25, respectively.
Use $\row T,\row W$ as the corresponding terminals without samples.
Call the results $\row A,\row B$. All the lengths from here on
refer to the new table. Use \eqref{eq:improved} in each line of
Table~\ref{tab:branch}. The right row is also the terminal, with
its own indicated sample length. The first five results have type 0
and the other four have both types by the same induction as before.
The two uses of $\row U_3$ give separate universal inequalities.
We select them at different places in the proof, independently of
the law. The coefficient $J$ matters for the exchange, while only
$a_0,d_0$ enter the final output.

\begin{table}[htbp]
\centering
\caption{The nine exchange rules in dependency order. The last two
columns give the observation and terminal lengths.}\label{tab:branch}
\small
\begin{tabular}{@{}cccccccc@{}}
\toprule
Result & Left & Right & Auxiliary & $\nu$ & Tag row & Obs. & Term.\\
\midrule
$\row U_1$&$\row U$&$\row C$&$\row A$&1&$\row U$&19&27\\
$\row U_2$&$\row U_1$&$\row C$&$\row A$&1&$\row U$&19&27\\
$\row U_3$&$\row U_2$&$\row C$&$\row A$&1&$\row U$&20&30\\
$\row Z$&$\row U_3$&$\row C$&$\row A$&1&$\row U$&15&22\\
$\row Q$&$\row U_3$&$\row C$&$\row A$&1&$\row U$&17&24\\
\midrule
$\row V_1$&$\row Q$&$\row V$&$\row B$&0&$\row V$&14&21\\
$\row V_2$&$\row Q$&$\row V_1$&$\row B$&0&$\row V$&14&21\\
$\row V_3$&$\row Q$&$\row V_2$&$\row B$&0&$\row V$&16&23\\
$\row V_4$&$\row Q$&$\row V_3$&$\row B$&0&$\row V$&10&15\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Finite checks and output}
For clarity, the following are the sign tests in the calculation.
Each comparison can be done by multiplying by positive denominators.
\begin{itemize}
\item Check nonnegative stored entries, the inequalities following
the row table in \secref{sec:rows}, $0<p,p_\circ<1$ where used,
$J>V+1$ and the identity for $J-V$. For \eqref{eq:E} check the
bound on $R_*$. Check $t>0$ in \eqref{eq:preform} and \eqref{eq:aux},
$L_1,N_1\ge0$ when substituted, and $Z'>0,U'\ge0$ for \eqref{eq:W}.
Check $D_T>0,j_T\ge0$ and compare \eqref{eq:Tclosed}
with direct elimination in \eqref{eq:T}--\eqref{eq:Tend}.
\item For each extracted pair check the signs in \secref{sec:nested}
and $K\ge1$, $L\ge2K$ after rounding. Equivalently in the final
table one can propagate independent nonnegative slacks in all three
inequalities in \eqref{eq:nest}. In the right side of \eqref{eq:last}
there are $2\cdot630+595=1855$ such coefficients over the 35
lengths. Of these 1830 are negative and the remaining 25 vanish
(the last second-line slack at each $12\le n\le36$).
\item In \eqref{eq:fixed} check $0<r_*<\min(J,V)$ and $A_*,B_*>0$.
In every free rule check $M_*>0$, $0<\lambda_*\le1/10$,
the hypotheses preceding \eqref{eq:recur} for the basic rule,
and \eqref{eq:induction}, \eqref{eq:guards} for the exchange
coefficient tests. In particular in the last nine calls
$M_*x>7.78$, $\lambda_*<0.023$, $A_*(J-V)-B_*-7J>218$.
All solves for $H_0$ have the required sign.
\end{itemize}
Each free row starts the twenty lower-bound steps again from zero.
Throughout the last table the output is fixed at $p_{24}$.
Only completed inequalities with their stored coefficients
pass from one branch to the other.

\begin{center}\small
\textbf{Exchange rows multiplied by $S$}\par\medskip
\begin{tabular}{@{}crrr@{}}
\toprule
Row & $SB$ & $SC$ & $Sz$\\
\midrule
$\row U_1$&46922253503265236052&27639365463533739821&1613275812056047\\
$\row U_2$&46918053748161490668&27636844019833686521&1613275426343152\\
$\row U_3$&46942354116291634152&27651281602236175086&1469523128052403\\
$\row Z$&46797163685480003171&27565104802866097305&2467605628373569\\
$\row Q$&46862401032200195260&27603795746751198451&1972170461765743\\
$\row V_1$&51794307929467421642&30573224214026373754&3113919689925701\\
$\row V_2$&51783135220853320649&30566534662520207604&3113177152764936\\
$\row V_3$&51871492490823041577&30618985055124871674&2458829784469745\\
$\row V_4$&51536355575051513378&30420430778929747064&5594243658857399\\
\bottomrule
\end{tabular}
\end{center}
Write $(B,C,Z_m)$ and $(f,g,z)$ for the \emph{integers} in rows
$\row Z,\row V_4$, and $d=B-C-S>0$. Using the ordinary output
\eqref{eq:ordinary} with these two rows gives
\[
 \frac{a_0}{d_0}=
 \frac{f(3B+2S+Z_m)+(2g+S+z)d}
 {f(3S+2C)+(f+2g+S)d}=\al .
\]
For its reduced numerator and denominator $N,D$ we obtain
\[
 1672168464505154134 D < S N < 1672168464505154135 D .
\]
For the first comparison keep $p_{24},p_0,\row E_0$ fixed and
rebuild the last sample table using the ordinary pair in the second
line of \eqref{eq:nest} throughout. From this table recompute
$\row E$ at length 16 and then $\row A,\row B$ at lengths 36 and
25. Use these rows and the replacement table in the same nine
calls. This gives $1.672168464905908750\ldots$. For the second
comparison retain the main recursive table and its $\row E,\row A,\row B$,
using $\row Z$ also in place of $\row Q$. This gives
$1.672168478164091867\ldots$.
These comparisons concern the two specified calculations only.

\section{Uniform finite directions}\label{sec:budget}
We finish the proof with explicit, deliberately generous bounds.
This is needed because a minimizing parent and an observation
maximizer can depend on the distribution. A list obtained by
following just one sequence of such choices would not suffice.

\subsection{The quantifiers}
Write $A_j(P)=\A^{\circ j}(P)$ and use the height of a reduced
rational, the maximum of the absolute numerator and the positive
denominator. We give a row a budget $e\ge100$ if the following
holds for every integer $P\ge2000$.
\begin{itemize}
\item The specified positions have height at most $P$. On each
side we allow up to $P$ arbitrary exceptional values, of unrestricted
height. We can include the specifications themselves among the
exceptions, or allow three more exceptions by starting with $P+3$.
\item The ordinary upper bounds on $\HH(A_e(P))$ outside those
exceptions, together with the specified bounds, imply the row,
for every joint law and every common condition.
\end{itemize}
For a sample bound the budget covers the heights and number of
multipliers. For a lower bound on an observation with centre $c$
we use the following stronger convention. The ordinary bounds may
require height $A_e(\max(P,\htq(c)))$, but the range for $\Gamma$
is the nonzero part of $\HH(A_e(P))$. For \eqref{eq:induction},
$\whG$ uses that same support range, up to $P$ additional forbidden
multipliers of arbitrary height and invariance for all affine maps of
height at most $P$ as in Lemma~\ref{lem:affine}. Its comparison class
is prescribed before optimizing. Bounds are uniform in these lists.
Enlarging a budget is harmless by nonnegativity of the maximum
coefficients. In particular no centre height is fed back into the
choice of multiplier range. This follows by normalizing the centre
as in \secref{sec:lottery} and only restoring the original coordinates
for ordinary positions at the end. In type 0 the change is a translation
of the position and in type 1 it is multiplication by $c$. The
observed random variable is unchanged. In particular,
normalization of a lower-bound input leaves its noise unchanged.
For a construction starting at a prescribed parent one may instead
normalize \emph{before} constructing the samples, using the new
difference as the noise in that construction. Parent information is
unchanged by the bijective relabelling of positions.

\key{Order of choices}
We first supply bounds on lists. A minimizer, a maximizing
multiplier or a probability vector on such a list may depend on
the whole law, including the probabilities of the common condition.
None of these choices depends on its realized value. When a new
random index is explicitly introduced, all positions of a row used
after conditioning on that index are common in the new coordinates.
An old lower bound can be called for any one of the allowed
exclusion lists. Its value $L_{\rm old}$ depends only on
$\mu,u,m,H_0$ and the numerical coefficients. It is the same for
each of those calls.

Here are elementary rules for the counts. There are at most
$(2H+1)^2$ positions of height at most $H$. A rational operation
on two of them gives height at most $2H^2$, so 100 successive
operations use at most $(2H)^{2^{100}}\le\A(H)$.
A nonconstant fractional linear map pulls back a list of $b$
exceptions to at most $b+1$ exceptions including its pole. For
an affine change, first bound the number of such exceptions, invoke
the row with this enlarged parameter, then convert back. For signed
extensions one can choose replacement integers up to $P+10$,
avoiding all original exceptional and specified points. In these
rules an extra $\A$ before a call and one after it suffice.
The initial rows have budget 100. In what follows $e$ is a common
upper bound on the already available budgets. An integer
\emph{level} $L$ means a height or count at most $A_L(P)$.
An old row of budget $e$ called with parameter $A_L(P)$ costs
level $L+e$. Parallel calls use a maximum. With heights and counts
bounded by $H\ge2000$, a choice of up to 20 rational indices has at
most $H^{60}$ possibilities, since $(2H+1)^2\le H^3$. Even
$10^{20}H^{60}<H^{70}<\A(H)$. This rule also handles indices in
lists of exceptions of arbitrary height, for \emph{counting only}.
We never use an exceptional value in a height calculation.

An ordinary output without specifications can always avoid a list of
$B$ bad positions. For an output set of size $n$ at most $Bn$
integer translates meet the list. Use a translate in
$\{0,\ldots,Bn\}$, carrying the weights with it. For a row with
specifications use the original specified positions and pull
exceptions back through the indicated change of variables.
When an unused margin is set to zero choose a fresh ordinary position
for it. Unused positions and the replacements in a signed extension
are chosen before the preceding row is called.

\key{Counting individual exclusions}
For each varying image reserve $P$ entries of its own bad list,
one zero, the original centre, three slots of the current parent
and up to three specifications. This gives $P+8$ values, even
counting overlaps. Only required exclusions are applied. In
particular a required specification is handled separately, never
discarded. Add one possible pole per nonconstant fractional linear
map. With at most three further scalar tests, one, two and three
pullbacks cost at most $P+12,2P+21,3P+30$, respectively.
We specify the tests below. These counts are for one choice of
the other indices, before taking any indicated union.

\subsection{Ordinary corners and samples}
For a corner with required multiplier height at most $P$, put
$H=A_{e+2}(P)$. Minimize over ordinary distinct nonzero $a,b$
of height at most $H$ and $c'$ of height at most $A_2(H)$,
also ordinary, nonzero and distinct. Extra exclusions of zero
and the normalized original centre may be imposed throughout.
Use $s$ of height at most $H$ in the second row, excluding $0,-1$
and exceptions under $c'+(c'-a)s$. The outer list uses that
same map or the original positions. For each $s,\omega$ use
$g'$ of height at most $H$ in \eqref{eq:child}. Exclude
$b,b+\lambda'$, original exceptions for $g'$ and $v$, zero
and collisions. Apart from $g'=b$, the equation $v=g'$ forces
$g'=a+\lambda'$. The map to $v$ is nonconstant.
The first outer list is obtained by $t\mapsto a+t$.
For $s$ there are at most two images (inner and outer)
and the two tests $0,-1$. For $g'$ use the images $g',v$ and
the tests $b,b+\lambda',a+\lambda'$. For $t$ there is just
one translated list. Thus $3P+30$ exceptions per call suffice,
covered by $\A(P)$. The formula for $v$ does not involve $c'$ and its height
is at most $\A(H)$, even with the additional noise factor $b$
used in the first exchange. Thus every child $(b;v,g')$ is in
the original minimization set. More precisely, the child has
first and last positions $b,g'$ of height at most $H$ and middle
position $v$ of height at most $\A(H)$. The determinant of the
map from $g'$ to $v$ is $\lambda'(b-a)\ne0$, and the numerator
of $v-g'$ is $(g'-b)(a+\lambda'-g')$. Thus we remove at most
two pullbacks of the original bad list and the stated individual
points. We use the minimum over the full set of ordinary triples
with the indicated bounds on each slot. The extra exclusions
used to realize a particular child do not restrict that minimum.

With prescribed parent there is no closure requirement. Include
$s_b$ when needed, separately from the ordinary list. It is neither
zero nor $-1$. The specified positions $s_b,b-a$ cost one $\A$
before calling the old rows. A normalized $c'=0$ in type 0 is
allowed in this calculation. All positions in these corner calls
are bounded by $A_5(H)$, so a factor $10e$ suffices for the
ordinary output or a corner with multiplier height $P$.

For \eqref{eq:basic} translate the output list by $A_{10e}(P)+1$.
The multipliers are $1,2$, the indicated nonzero differences
and $a_j+1/b$ with $b$ in the translated list. Even for length
1500, the heights and counts fit in $A_{12e}(P)$.
For \eqref{eq:nest}, include all possible $\beta_{k+1}=-1/t$
from these ordinary lists. Preparing a position $t$ means including
$(a_j+t)/\beta_j$ for every relevant $j$ and every possible
$\beta_j$. For $t=-a_{k+1}$ the numerators are nonzero.
For the shorter list use the first admissible integer $\lambda$
from the proof of Lemma~\ref{lem:nested}. At the last stage
prepare $1/t-a_n$ for the inner and $-a_n/(1+s)$ for the outer
list, respectively for $j\le n$ and $j\le n-1$.
Poles and zero numerators exclude at most $n+1$ positions per
side. The point $-1$ in \eqref{eq:last} was paid for separately.

The initial lists and the final $\row E$ positions in these calls
fit in $A_{20e}(P)$, taking $P+100$ if needed. If $H$ bounds
heights and counts through the previous lengths, $\lambda\le37H+1$.
Each new multiplier uses a single $\beta_j$ and fewer than 100
arithmetic operations, so its height and the new list size are
bounded by $A_2(H)$. Indeed the union of candidate
$\beta_j$ has size at most $37H+1$. There are at most
$38+37H+2H^3$ target positions, from the negative differences,
the shorter lists with one fixed admissible scaling for each,
and the two final lists. Multiply by $37(37H+1)$ and add two for
$1,2$. This is less than $H^8$. Use one level for the scaling
and one for the resulting multipliers.
There are at most 36 successive lengths,
and $k(2n+1-k)+2\le1406$. A budget of $10^3e$ suffices for
either table. Hashing uses no new real multipliers.

\subsection{Observation and copy calls}
First prepare all sample multipliers. The maps from $s$ to shifted
centres following \eqref{eq:observation} are nonconstant.
Pull back zero, poles, specified positions and, when an ordinary
centre is needed, the ordinary exceptions. With the outer list
there are at most $3P+30$ exceptions. The two images are
the outer position and shifted centre, with the pole allowance
above and zero excluded for $s$. A specified $s_*$ cannot be
removed. At this fixed point each $\lambda$ gives just one
inner pullback in $\alpha$, hence at most $P+8+1\le P+10$
exclusions among positive integers. Choose $\alpha$ among the first
$1+(P+10)|\LL|$ positive integers to avoid these inner exceptions
there for \emph{all} possible $\lambda$, before choosing the sample
maximizer. In \eqref{eq:E} the centre from the corner can first
be normalized to zero. For a fixed parent its height can instead
be included in $P$. In the type 1 case $c\ne0$ is essential.
For fixed nonzero $\lambda$ the two centre maps as functions of
$s$ have respective determinants $\lambda\alpha$ and
$-c\lambda\alpha$ when written with denominators $\lambda\alpha s$
and $\lambda\alpha s-1$. The same calculation in $\alpha$ uses
$\lambda s_*$ in place of $\lambda\alpha$. For the shifted bound
on the inner list the multiplier $\gamma(j-b)/(j-c)$ has determinant
$\gamma(b-c)$ as a function of $j$. We omit $b,c$ from its ordinary
list and handle a margin at $b$ by the second assertion of
\eqref{eq:shift}. For the terminal with no specifications we can
normalize its centre first, as the terminal only needs ordinary
positions. In the prescribed case we include $b,a,c'$ in the
parameter for heights.

After the sample list is available, allow two applications of
$\A$ for $\alpha$ and the exclusions, $10e$ for the output, two
for the shifted centre, $e$ for a conditioned row and two for
$\gamma(j-b)/(j-c)$ from \eqref{eq:shift} and the coordinate
changes. In particular $100e$ suffices for the multiplier range
in a terminal comparison. Invoke the corner with that range,
including also the original position if needed. This uses at most
$10^3e$ for \eqref{eq:E} or \eqref{eq:preform} with ordinary
samples (the $12e$ cost above is included).

\key{Nested lists in the copy argument}
After computing $\row E$ put $e'=10^3e$. In \eqref{eq:copies} let
$I_2$ consist of ordinary positions up to $A_{10e'}(P)$, omitting
zero and the specifications. This suffices for the old conditional
rows, including zero-margin replacements. Take $I_1$ with the same
exclusions up to $A_{10^4e'}(P)$. For every $v\in I_2$ the call
to \eqref{eq:preform} under $S_1$ needs at most
$A_{10^3e'}(A_{10e'}(P))$ on the ordinary lists. Thus all required
inner points have bound $\mu-e_1$ under $S_1$, since they lie
in $I_1$. The unchanged outer bound follows by redrawing.
Finally use \eqref{eq:preform} unconditionally at a minimizer
in $I_1$. Here only $\mu$ is needed, so we can extend both input
lists up to $A_{2\cdot10^4e'}(P)$ without redefining either minimum.
In particular we never extend the saving $e_1$ beyond its list.
Including the preparation of $\row E$, a factor $10^8$ on $e$
suffices for both updates when sample tables are already available.

\subsection{Preparing a shared lottery}
In a fixed or basic free call, include the old lower bound, if
present, and the available auxiliary rows in $e$.
First reserve the terminal range $A_{100e}(P)$ and the old range
$A_e(P)$. Use the ordinary corner with parameter $A_{101e}(P)$
for the minimizing parent. Exclude the original centre and zero.
All these positions fit in $A_{120e}(P)$ and, including the
restoration of the terminal centre for ordinary positions, in
$A_{230e}(P)$. For a fixed parent the specifications are given
at the outset and $c=c'$ is allowed.

Put $I=A_{20e}(P)$, $I'=A_{e+2}(I)$. Take $d_j$ from $I+1+\HH(I)$
and columns from $I'+1+\HH(I')$. At any $s,\omega$ remove columns
for which some $j$ makes \eqref{eq:child} singular, gives a collision
or sends $g'$ or $v$ to zero, $c,b$, a specified point or an
exception. Each test is fractional linear or a single excluded
value. For each $j$ use the images $g',v$ and the same three
scalar tests on $g'$ as in the ordinary corner. Even reserving
$2P+30$ separately for each image gives at most
$(4P+60)(2I+1)^2<\A(I)$ exclusions.
Indeed for each $j$ the map $\beta\mapsto g'$ is affine
with slope $1/d_j$, and the pullback determinant for $v$ with
denominator $\beta+d_j(c-b-\lambda')$ is $d_j\lambda'(b-a)$.
Writing $\beta=I'+1+t$ puts the inner coordinates at
$(P_{c,3}+(I'+1)D_3/d_j,D_3/d_j)$. The first outer row uses
$a+t$, independent of the index. Its ordinary positions are
parameterized separately from those of the first inner row.
The second row uses the same exceptions as in the ordinary corner.
The columns removed may depend on $s,\omega$. The lottery may not.
To bound $\Gamma$ for the original input include
$\kappa/(c-b)$ and $\gamma(v-g')/(v-c)$, as well as the multipliers
for every position used in \eqref{eq:eW}. For each such position $j'$
other than $g',c$ the latter multiplier is
$\gamma(j'-g')/(j'-c)$. Include the comparison multipliers
$\kappa,\kappa f_{j\beta}$ and their reciprocals. All are formed
after the ranges of the terminal and old calls have been fixed.

Indeed, with $H=A_{300e}(P)$ form the list of all defined nonzero
$f_{j\beta}$ \emph{before} the removals, for the chosen parent.
Take every possible sample multiplier as well. For the product
construction of \secref{sec:lottery} there are at most $H^6$
factors of height at most $\A(H)$. The products, including one
shift, have height at most $\A(H)^{H^6(10^{20}+1)}<A_2(H)$.
For each product, shift, $j,\beta,\lambda$ and outer exception,
at most one $\kappa_*$ is forbidden, since $s_{\rm out}$ is a
nonzero constant divided by $\kappa_*$. There are fewer than
$H^{50}(10^{20})^{H^6}+1<A_2(H)$ candidates to exclude.
Choosing the first admissible positive integer thus costs at most
$A_5(H)$ for the resulting positions. For \eqref{eq:eW} now
include the heights of $v,g',b$ and call the known auxiliary row.
The multipliers in \eqref{eq:shift} are computed for all its
ordinary positions. Including restoration of the input coordinates
for ordinary positions only, $10^4e$ is sufficient for a fixed
rule or one basic lower-bound step.

For the final ordinary use of any iterated lower bound, reserve its
multiplier range first. Apply the minimizing corner with that
parameter and then invoke the bound at the resulting centre.
For example a range of level $e$ needs at most $e+10e$ for the
corner and another $e$ for the old ordinary positions, plus two
levels for changes of coordinates. This costs less than $100e$.
No multiplier range is chosen from the height of this centre.

\subsection{Order for the exchange rule}
Here the class for an old lower bound can be requested with an
enlarged parameter, at the cost of its old budget. We spell out
why neither this enlargement nor the common endpoints in
\eqref{eq:b} cause a circular dependence.
\begin{enumerate}
\item Put $H=A_{10e}(P)$. Reserve $s,t_1$ and the first tag-row
positions $r$ of height at most $H$. For $s$ the original position
is $c_0+(c_0-a_0)s$, and for $t_1$ it is $v$. Their exceptional
preimages have size at most $2P+30$ each. Allow two lists
per variable, with $0,-1$ excluded for $s$ and $0,1$ for $t_1$.
For every remaining pair, exclude $\omega$ making $g'$ forbidden,
zero, the original centre, $w$ or $v$. This is one pullback,
with $w$ already a parent slot and $v$ one extra test.
Thus $P+30$ per pair suffices, giving at most $(P+30)(2H+1)^4$.
The affine coefficients $r,(r-1)/k_1$ depend only on the reserved
choices. Thus $P_1=A_{10}(H)$ covers both the coefficient heights
and the exclusion count \emph{before} the parent is chosen.
The excluded values themselves may be specified afterwards.
Indeed $v=(a_0t_1-w)/(t_1-1)$ has determinant $w-a_0$,
and for fixed admissible $s,t_1$ the affine map
$\omega\mapsto g'$ has nonzero slope $wk_1$. Removing preimages
of the forbidden values can therefore be done simultaneously
before maximizing over laws of $\omega$.
\item Use the old range $A_e(P_1)$ in the first ordinary minimization.
Take $a_0,w$ up to $A_{10e}(A_e(P_1))$, and $c_0$ up to ten
further applications of $\A$. This contains all ordinary children
as above, including the factor $w$ in the noise. The averaged
children used subsequently need not be in the minimizing set.
The parameter for the old lower bound is $P_1$, even when the
height of $c_0$ exceeds $P_1$. All first-stage heights and counts,
including ordinary positions, fit in $H_2=A_{100e}(P)$.
\item For $s_2,\tau$ and the second tag row allow
$H_3=A_{10e}(H_2)$. Pull back the exceptions for $b$, including
$b=g'$, and exclude $\tau=0$ and $t_2=0$ simultaneously for every
$g'$. This is one pullback per $g'$, with at most three extra
tests ($b=g'$, $\tau=0$, $t_2=0$), since $t_2=1$ only at zero.
This costs at most $(P+30)(2H_2+1)^2$ positions.
The $s_2$ list uses $v+(v-w)s_2$ with the same count as for
$s$. For each $g'$ exclude all
$\omega'$ leading to an inadmissible $a$ for any remaining
$s_2,\tau$, including $a=g',b,0,c$. Again one pullback suffices,
with $g'$ a parent slot and $b$ one extra test. This and the affine maps
$r,(r-1)/k_2$ are covered by $P_2=A_{10}(H_3)$ before the
second maximizing law is chosen. Indeed $b=w+w/\tau$ has
determinant $-w$, and $t_2$ is affine with nonzero slope
$(w-g')/w$. For each $g'$ the map $\omega'\mapsto a$ has
nonzero slope $g'k_2$. At most $(P+30)(2H_3+1)^4$ exclusions
suffice for that law. We may use different laws at different $g'$,
while the $\tau,s_2$ lists are common. The old bound and ordinary
corner on this occasion fit in $A_{300e}(P)$.
\item Reserve both the old lower bound for the zeroth coupling
and the terminal range for the first, for every possible final
parent. Use the preceding column construction with the enlarged
height and count bounds. All lists through this point fit in
$H_4=A_{10^{10}e}(P)$, since starting at $A_{300e}(P)$ one may use
$300e$ more compositions for terminal and column preparation,
then count their finite products of indices by two more
applications of $\A$. Only positions and multiplier values
are counted, never the number of probability laws. Union all
factor comparisons and all outer exclusions, also including
the original requirements of \eqref{eq:induction}. Both the
comparison and the actual $s_{\rm out}$ are nonzero multiples
of $1/\kappa$ for each candidate $\lambda$. The affine lemma
with parameter $A_{20}(H_4)$ covers this list (each entry uses
fewer than 100 operations on at most 20 of these indices).
Use four further compositions for its support and call
\eqref{eq:eW} and \eqref{eq:shift} as above. This produces a
\emph{single} law of $1/\kappa$ that belongs to the class for
the new statement. The earlier maximizers $\omega,\omega'$
were for the old statements only.
\end{enumerate}
In particular $10^{80}e$ is more than sufficient for one exchange
lower-bound step, with the table already prepared. All comparisons
involving random rescalings were made conditionally on the
rescaling, with common row positions. This proves the budget
convention by induction, starting with the zero lower bound.

\key{Level calculation for the two exchanges}
The following upper bounds detail the order of the calls.
All entries are numbers of compositions from $P$. In the second
column $L_1=10e+10$ and $L_2=110e+10$ denote the levels of
$P_1,P_2$ only in this table. The extra constant levels cover
rational operations and counting as above.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & Upper cost & Reserved level\\
\midrule
First parent including $c_0$ & $L_1+e+10e+10$ & $21e+20$\\
First calls and scaled positions & $21e+20+10e+5$ & $100e$\\
Common second lists & $100e+1+e+3$ & $110e$\\
Second old range and corner & $L_2+e+10e+4$ & $300e$\\
Terminal, old range, columns & $300e+100e+10e+4$ & $600e$\\
Pooled indices & $600e+2$ & $10^{10}e$\\
Common law and auxiliary calls & $10^{10}e+20+4+5+e+6$ & $10^{80}e$\\
\bottomrule
\end{tabular}
\end{center}
\key{How to read the allowances}
One level pays for a block of at most 100 rational operations
or for a count as above. For each $P_i$ the ten levels after
the initial lists allow one for $k_i$ and the affine coefficients,
one for counting forbidden values and eight in reserve.
Read the table from top to bottom as follows.
\begin{itemize}
\item From $L_1$ spend $e$ on the old range and $10e$ on
$a_0,w$. The last ten levels allow two for the enlarged middle
slot $c_0$ and eight in reserve.
\item Starting at that parent bound, $10e$ covers the old
ordinary calls and corner in parallel. The next five levels
allow one each for products such as $w\omega$, the endpoints
$g',v$, the coordinate scales, the resulting ordinary and tag
positions, and counting. The factor $w$ in the minimizing
corner is already covered by its middle slot estimate.
\item From $100e$ use one level to count the common $\tau$
exclusions over $g'$, then $e$ for the old rows. Allow three
for changes of coordinates, list sizes and spare room. For
the full lists at $110e$ form $t_2,b$ within the operations
charged to $P_2$.
\item From $L_2$ use $e$ for the old range and $10e$ for
the corner. The four further levels allow the products involving
$\omega'$, the new endpoints and scales, the resulting positions
and the counts, in that order.
\item From $300e$ take the maximum of $100e$ for the terminal,
$e$ for the old range and $21e+2$ for the column lists. Allow
$10e$ for the corner and four levels for translations, child
positions, factors and comparison coefficients before the draw.
\item The two levels after $600e$ count tuples and take the
union over the possible parents, with at most 20 indices
altogether per entry.
\item Of the next twenty levels, one forms the maps and one
counts exclusions, leaving eighteen spare. Lemma~\ref{lem:affine}
uses four for the support. Allow five for reciprocation, the
scaled parameters, outer positions, shifted positions and the
auxiliary input bound. The auxiliary row costs $e$. Of the
last six allow one each for shift multipliers, inverses, unions
and final restoration of ordinary coordinates, with two spare.
\end{itemize}
In particular the last support fits inside the allowed range of
the new maximum. The comparisons for that law require the
original maps and exclusions and those coming from the final
parents. These are lists of positions and maps independent of the
probabilities assigned to the prior lists.

\subsection{Total and change of coordinates}
In one early round the cost factor is bounded by $10^{300}$.
Indeed the specified updates cost $10^8$, the fixed steps in
parallel $10^4$, and a free rule including twenty lower-bound
steps and the final corner at most $10^{84}$. The updates of
$\row C,\row U$ can be parallel, with $\row V$ following.
One exchange rule including its twenty steps and final corner
costs at most $10^{1700}$, hence $10^{4000}$ per later round.
Allow $10^{100}$ for the first table and associated preparation,
and a factor ten for the output. Through round 24 the budget is at most
$10^{36903}$, since $2+16\cdot300+100+8\cdot4000+1=36903$.
The new $\row E_0$, table, $\row E$ and fixed auxiliaries together
cost a further factor $10^{100}$. Count all nine rows sequentially
and include the output. The exponent in the budget is at most
\[
 36903+100+9\cdot4000+2=73005<100000 .
\]
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Take $P=2000$ and no input exceptions. The budget is covered
by $M$. By the certificate and the ordinary corner we have $p=1/\al$
in \eqref{eq:output} on $\HH(M)$. Lemma~\ref{lem:graphs} removes
the graph restriction. Take
$D=X_0-Y_0$ and $A=Y_0+(M+1)D$. Then
\[
 A+tD=(M+1+t)\big[X_0+\big((M+1+t)^{-1}-1\big)Y_0\big].
\]
The factor is positive, so the entropies agree. All positions
are fixed rationals and $|R|\le(2M+1)^2$. This proves
\eqref{eq:main} with \eqref{eq:fraction}.
\end{proof}

\newpage
\section*{Authorship, AI assistance and verification}
Yu Masumoto directed this project. OpenAI Codex was used extensively
for mathematical exploration, derivation of the inequalities,
selection and checking of the rational parameters, and drafting
this manuscript. Anthropic Claude assisted with earlier drafts,
proof audits and arithmetic checks. These uses included the development
of mathematical arguments as well as exposition. Separate programs
checked the rational calculation, including a forward calculation
of the slacks in the last sample table. Symbolic checks cover the
transcribed rational maps and the
arithmetic of the height bounds. Additional checks compare the
printed schedules with the computed calls and extract selected
maps directly from the source. The proof supplies the argument
that these choices cover all required positions. Some local algebraic identities
and integer comparisons have been checked in Lean. The entropy
arguments, the direction construction and the theorem as a whole
have no Lean verification. Codex and Claude separately implemented
the calculation from the initial rows for the preceding revision.
Claude used intermediate results from Codex to locate a transcription
error in its own first implementation, so the comparison was not
blind. The present revision clarifies the exposition. No human
peer review of this manuscript is reported.


\begin{thebibliography}{99}
\raggedright
\bibitem{Davis}
C.~Davis, \emph{A strict improvement in the finite-slope
sum-difference problem} and
\emph{An explicit, very small gap in the sum-difference exponent},
online notes, \href{https://itsdavis.com/solved-conjectures/results/arithmetic-kakeya/strict/}{strict inequality}
and \href{https://itsdavis.com/solved-conjectures/results/arithmetic-kakeya/gap/}{explicit gap},
accessed 28 December 2026.

\bibitem{Dim}
Dimweaker, \emph{Katz--Tao restricted sum--difference bound},
\href{https://github.com/Dimweaker/c3b-katz-tao-5435582-2985125/tree/f1fde600a40895638dd1fa5d4051adcf8f8f33b1}{repository revision f1fde60} (2026).

\bibitem{Eriksson}
L.~Eriksson, \emph{Breaking the Pure-Shannon Barrier for the
Katz-Tao Sum-Difference Exponent $C_{3b}$ via Two Matus Cuts on
the Seven-Vertex Coupling},
\href{https://airr.science/papers/ARR-2026-475Q9MVKSK8HXS82/versions/v1/}{AIRR working paper, version 1} (2026).

\bibitem{Farnamfar}
A.~Farnamfar, \emph{A new record for the Katz--Tao sum-difference
exponent}, \href{https://arxiv.org/abs/2611.19594}{arXiv:2611.19594} (2026).

\bibitem{GR}
B.~Green and I.~Z.~Ruzsa, \emph{On the arithmetic Kakeya conjecture
of Katz and Tao}, \href{https://arxiv.org/abs/1712.02108}{arXiv:1712.02108} (2017).

\bibitem{KT}
N.~H.~Katz and T.~Tao, \emph{New bounds for Kakeya problems},
\href{https://arxiv.org/pdf/math/0102135}{arXiv:math/0102135v1}
(2001), listed as \emph{New bounds on Kakeya problems}
in the \href{https://arxiv.org/abs/math/0102135}{arXiv record}.

\bibitem{Masumoto}
Y.~Masumoto, \emph{Arithmetic Kakeya: finite-direction upper bound
below 1.672442091935091373}, research note (2026),
\href{https://github.com/masmt555/arithmetic-kakeya-bound/tree/932795211dbb03efa0db9c02c7b8d4563406daaf/finite-directions-167244209}{archived repository revision 9327952},
with proof in Japanese.

\bibitem{PZ}
C.~Pohoata and D.~Zakharov, \emph{Generalized arithmetic Kakeya},
\href{https://arxiv.org/abs/2411.13395}{arXiv:2411.13395} (2024).

\bibitem{Shin}
T.~Shin, \emph{A Gaussian lower bound construction for the sum-difference
constant}, \href{https://arxiv.org/abs/2612.36044}{arXiv:2612.36044} (2026).

\bibitem{Tao}
T.~Tao, \emph{Sum-difference exponents for boundedly many slopes,
and rational complexity}, \href{https://arxiv.org/abs/2511.15135}{arXiv:2511.15135} (2025).

\bibitem{Tomar}
T.~S.~Tomar, \emph{Certified upper bounds for two sum-difference exponents},
\href{https://hexagonmath.org/pdf/2611.00469v1}{Hexagon 2611.00469v1} (2026).
\end{thebibliography}
\end{document}